\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,microtype,booktabs,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage{tikz}
\usetikzlibrary{arrows.meta,fit}
\definecolor{arrowblue}{RGB}{14,57,90}
\definecolor{cutred}{RGB}{154,53,15}
\tikzset{
 arrow/.style={draw=arrowblue,-{Stealth[length=1.9mm,width=1.45mm]},line width=.65pt},
 vertex/.style={text=black,inner sep=1.7pt,font=\small},
 map/.style={fill=white,inner sep=1.3pt,font=\small,text=black}}
\usepackage{mathtools}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\usepackage{refcount}
\hypersetup{pdftitle={Refined attractor Donaldson–Thomas invariants of toric quivers},pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newcommand{\dv}{\mathbf d}\newcommand{\uv}{\mathbf u}
\newcommand{\dimvec}{\operatorname{\underline{dim}}}
\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\basisvec}[1]{\mathbf e_{#1}}
\newcommand{\regvec}{\boldsymbol{\delta}}
\newcommand{\primvec}{\mathbf v}
\newcommand{\parvec}{\mathbf h}
\newcommand{\thinmod}{\mathcal M_{\sigma}}
\newcommand{\univfam}{\mathcal E}
\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\Ext}{\operatorname{Ext}}\newcommand{\Exp}{\operatorname{Exp}}\newcommand{\Spec}{\operatorname{Spec}}
\title{Refined attractor Donaldson--Thomas\\invariants of toric quivers}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We compute the unframed refined Donaldson--Thomas invariants at attractor stability for cyclic McKay quivers of type $\frac1N(1,1,-2)$, the single-impurity phases of $Y^{p,q}$, their vertex splits $X^{p,q}$ and all $2q-1$ horizontal cuts of Oota and Yasui for $Z^{p,q}$. The formulas hold for $N\ge3$ and $0<q<p$, including nonprimitive dimension vectors. In these families only vertex vectors and multiples of the all-ones vector contribute, with two additional series of value $-y$ in even cyclic order. This proves Conjectures 6.9 and 6.11 of Mozgovoy and Pioline. The main step is a reduction for consistent torus dimers. A determinant of relative Ext on the moduli space of thin representations reduces vanishing to dimension vectors with equal multiplicities on a proper support. For the three families indexed by $(p,q)$, we settle this remaining problem by local calculations on bounded strips and a path argument for the horizontal cuts. We also determine the spectra of 34 phases of $X^{3,q}$ and $Z^{3,q}$ for $q=1,2$.
\end{abstract}

\section{Introduction}
Attractor stability assigns a stability condition to each dimension vector of a quiver. In the toric case the refined invariants on the diagonal are known from the toric diagram~\cite[Theorem~3.8]{Des}. Which dimension vectors contribute off the diagonal? Two quivers on six vertices illustrate the issue. The cyclic quotient of type $\frac16(1,1,-2)$ and the standard $Y^{3,2}$ quiver have the same diagonal invariant. At $(1,2,1,2,1,2)$ their invariants are $-y$ and $0$, respectively.

We give a geometric reduction of the off-diagonal problem and apply it to four families of quivers with potential. The reduction separates a question about the support of a module from the possible multiplicities at its vertices. For cyclic groups of even order we first retain only the parity grading. The stable factors for this grading are rigid Kronecker representations, and the remaining maps form an oriented cycle. For the remaining families, local consequences of the Jacobian relations suffice to rule out every proper support with at least two vertices at equal multiplicity.

\subsection{Quivers with potential and stability}\label{sec:notation}
Let $Q=(Q_0,Q_1,s,t)$ be a finite quiver with tail and head maps $s,t:Q_1\to Q_0$. We work over $\C$. We compose paths from right to left and use brackets to list arrows in traversal order. For a cycle
$\alpha_1,\ldots,\alpha_l$ we set
\begin{equation}\label{eq:paths}
 [\alpha_1\cdots\alpha_l]=\alpha_l\cdots\alpha_1
       \pmod{[\C Q,\C Q]},\qquad
 \partial_\alpha[\alpha_1\cdots\alpha_l]=
 \sum_{\alpha_j=\alpha}\alpha_{j-1}\cdots\alpha_1\alpha_l\cdots\alpha_{j+1}.
\end{equation}
Empty factors are omitted. A potential $W$ is a finite linear combination of cycles modulo cyclic permutation. We use the ordinary Jacobian algebra
\[
 J=J(Q,W)=\C Q/(\partial_\alpha W\mid\alpha\in Q_1)
\]
and all its finite-dimensional left modules, with no nilpotence condition or framing. Thus $M=((M_i)_i,(M_\alpha)_\alpha)$ has $M_\alpha:M_{s(\alpha)}\to M_{t(\alpha)}$ and $(\partial_\alpha W)(M)=0$. A submodule $L\subseteq M$ consists of spaces $L_i\subseteq M_i$ with $M_\alpha L_{s(\alpha)}\subseteq L_{t(\alpha)}$.

\paragraph{Dimension vectors.}\label{par:dim}
Let $\basisvec i$ denote the $i$th standard basis vector. We write
\[
 \dv=\dimvec M=(\dim_\C M_i)_i\in\Z_{\ge0}^{Q_0},\qquad
 \operatorname{supp}\dv=\{i:d_i>0\},\qquad
 \one_S=\sum_{i\in S}\basisvec i,\qquad \regvec=\one_{Q_0}.
\]
Throughout, \emph{thin} means of dimension vector $\regvec$. Write $[0,\dv]_{\Z}=\{\uv\in\Z^{Q_0}:0\le u_i\le d_i\ \forall i\}$. For $\dv\ne0$ its primitive generator is $\dv/\gcd_i d_i$.

\paragraph{Weights.}\label{par:weights}
For a weight $\chi\in(\mathbb R^{Q_0})^*$ put $\chi_i=\chi(\basisvec i)$, $\chi(\uv)=\sum_i\chi_i u_i$, $\ell(\uv)=|\uv|=\sum_i u_i$ and $\dv^\perp=\{\chi:\chi(\dv)=0\}$. The slope of a nonzero dimension vector is $\mu_\chi(\uv)=\chi(\uv)/|\uv|$. Our sign convention is
\begin{equation}\label{eq:ss}
 M\text{ is }\chi\text{-semistable}\quad\Longleftrightarrow\quad
 \mu_\chi(\dimvec L)\le\mu_\chi(\dv)\quad(0\ne L\subsetneq M).
\end{equation}
Stability requires strict inequality. For $\chi\in\dv^\perp$ the identity $\chi(\dimvec L)=-\chi(\dimvec(M/L))$ gives two equivalent tests for semistability
\[
 \chi(\dimvec L)\le0\quad\text{for all submodules},\qquad
 \chi(\dimvec(M/L))\ge0\quad\text{for all quotients}.
\]

The skew form, attractor weight and radical are given by
\begin{equation}\label{eq:weight}
 \theta_{\dv}(\uv)=\langle\uv,\dv\rangle_Q
   =\sum_{\alpha\in Q_1}
   (u_{t(\alpha)}d_{s(\alpha)}-u_{s(\alpha)}d_{t(\alpha)}),
 \qquad \operatorname{rad}Q=\{\dv:\theta_{\dv}=0\}.
\end{equation}
In particular $\theta_{\dv}(\basisvec i)$ is the incoming sum minus the outgoing sum, weighted by the dimensions at the opposite endpoints. A weight $\tau\in\dv^\perp$ is \emph{admissible for $\dv$} if, for every $\uv\in[0,\dv]_\Z$,
\begin{equation}\label{eq:admissible}
 \begin{aligned}
 \uv\notin\mathbb Q\dv&\ \Longrightarrow\ \tau(\uv)\ne0,\\
 \theta_{\dv}(\uv)\ne0&\ \Longrightarrow\ \tau(\uv)\theta_{\dv}(\uv)>0 .
 \end{aligned}
\end{equation}
The first condition alone defines genericity for $\dv$. We use $\sigma$ for a generic thin weight, that is, a generic weight for $\regvec$.

\subsection{Refined attractor invariants}\label{sec:normalization}
Write $V_{\dv}$ for the space of representations of the underlying quiver, before imposing relations. Its change-of-basis action and trace function are
\begin{equation}\label{eq:rep}
 \begin{aligned}
 V_{\dv}&=\prod_{\alpha:i\to j}\Hom(\C^{d_i},\C^{d_j}),&
 G_{\dv}&=\prod_{i\in Q_0}\mathrm{GL}_{d_i}(\C),\\
 (gB)_\alpha&=g_{t(\alpha)}B_\alpha g_{s(\alpha)}^{-1},&
 f_{\dv}(B)&=\operatorname{Tr}W(B).
 \end{aligned}
\end{equation}
The open set $V_{\dv}^{\tau\text{-ss}}$ is defined by~\eqref{eq:ss} for quiver subrepresentations. Varying $B_\alpha$ by $C_\alpha$ contributes $\operatorname{Tr}((\partial_\alpha W)(B) C_\alpha)$ to the differential. The trace pairing is perfect, so
\[
 \operatorname{Crit}(f_{\dv})\cap V_{\dv}^{\tau\text{-ss}}
   =\operatorname{Rep}_{\dv}(J)^{\tau\text{-ss}} .
\]
Below, emptiness of the semistable locus always refers to this intersection.

\paragraph{The stack coefficient.}\label{par:stack}
Use monodromic vanishing cycles with the shift for which $\phi^{\rm mon}_0\mathbb Q=\mathbb Q$. For a complex $\mathcal F$ on $U$ put
\[
 P_c(U,\mathcal F;y)=
 \sum_{i,j}(-1)^i y^j\dim\operatorname{Gr}^{W}_j H_c^i(U,\mathcal F),
\]
where $\dim$ denotes the rank of the graded piece for the monodromic weight filtration. We write $[U]=P_c(U,\mathbb Q;y)$ for ordinary classes and specialize $\mathbb L=[\mathbb A^1]=y^2$, $\mathbb L^{1/2}=-y$~\cite[\S2.2]{DavW}, \cite[(2.4)--(2.7), Remarks~2.1--2.2]{Des}. The unframed stack coefficient is
\begin{equation}\label{eq:stack}
 A_\tau(\dv;y)=
 (-y)^{\dim G_{\dv}-\dim V_{\dv}}\,
 \frac{P_c(V_{\dv}^{\tau\text{-ss}},\phi^{\rm mon}_{f_{\dv}}\mathbb Q;y)}
      {[G_{\dv}]},\qquad
 [G_{\dv}]=\prod_i\left(y^{2d_i^2}\prod_{a=1}^{d_i}(1-y^{-2a})\right).
\end{equation}
See~\cite[Remark~2.6, (2.44)]{MP} for the virtual normalization. Vanishing cycles are supported on the critical locus. Thus an empty semistable locus implies $A_\tau(\dv;y)=0$.

\paragraph{Integer invariants.}\label{par:bps}
On $\mathbb Q(y)[[T]]$ the Adams operations act by substitution. For $f$ of zero constant term we use the plethystic exponential
\begin{equation}\label{eq:adams}
 \psi_k f=f(T^k,y^k),\qquad
 \Exp(f)=\exp\!\left(\sum_{k\ge1}\frac{\psi_k f}{k}\right).
\end{equation}
In particular $\psi_k(-y)=-y^k$. Fix a primitive dimension vector $\primvec$ and an integer $b\ge1$. For $\tau$ admissible for $b\primvec$, define the integer refined Donaldson--Thomas (BPS) invariants $\Omega_\tau$ by
\[
 1+\sum_{m=1}^b A_\tau(m\primvec;y)T^m
 \equiv\Exp\!\left(\frac{\sum_{m=1}^b\Omega_\tau(m\primvec;y)T^m}{y^{-1}-y}\right)
 \pmod{T^{b+1}} .
\]
This is the unframed normalization of~\cite[(2.47), (3.28)--(3.29)]{MP} and~\cite[(2.13)]{Des}. The congruence determines the invariants recursively. In particular, in a nonprimitive degree one must account for the contributions of lower degrees on the ray.

For $1\le m\le b$ set
\[
 A_*(m\primvec;y)=A_\tau(m\primvec;y),\qquad
 \Omega_*(m\primvec;y)=\Omega_\tau(m\primvec;y).
\]
These definitions are independent of $b$ and $\tau$. Indeed, the boxes are nested and $\theta_{m\primvec}=(m/b)\theta_{b\primvec}$, so $\tau$ is admissible in every degree through $b$. For $0<t\ll1$ the weight $(1-t)\theta_{b\primvec}+t\tau$ has exactly the signs of $\tau$ on the largest box. Keeping those signs, we can make an arbitrarily small further perturbation to
\[
 \widetilde\tau\in\primvec^\perp\setminus
 \bigcup_{\uv\in\Z^{Q_0}\setminus\Z\primvec}\uv^\perp.
\]
The excluded sets are countably many proper hyperplanes in $\primvec^\perp$. This perturbation achieves the genericity of~\cite[Remark~3.3]{MP} and preserves all semistable opens through degree $b$. In degree $m$ the weight $(m/b)\widetilde\tau$ can be taken arbitrarily close to $\theta_{m\primvec}$. Perturbation independence~\cite[Theorem~3.7]{MP} therefore applies degree by degree.

Passing to the limit in the congruence gives
\begin{equation}\label{eq:ray}
 1+\sum_{m\ge1}A_*(m\primvec;y)T^m
 =\Exp\!\left(\frac{\sum_{m\ge1}\Omega_*(m\primvec;y)T^m}{y^{-1}-y}\right).
\end{equation}
Thus we may compute the stack coefficients using different admissible weights in different degrees. Vanishing of all stack coefficients on a ray implies vanishing of all its integer invariants.

\subsection{A reduction for torus dimers}
We use a connected quiver embedded in an oriented torus. Its faces are disks bounded by directed cycles of length at least three. Each arrow occurs once in a positive face and once in a negative face, with the signs given by the two orientations. The potential is the sum of the positive cycles minus the sum of the negative ones. The dual bipartite graph is the dimer. We assume consistency, expressed by positive real charges $r_\alpha$ satisfying
\begin{equation}\label{eq:R}
 \sum_{\alpha\in f}r_\alpha=2,\qquad
 \sum_{\alpha\ \mathrm{incident\ to}\ i}(1-r_\alpha)=2
\end{equation}
for every face $f$ and vertex $i$, counting incidences~\cite[Theorem~10.1]{Bock}. Incoming and outgoing arrows alternate at each vertex. In particular
$\#s^{-1}(i)=\#t^{-1}(i)$ for every $i$, or equivalently $\theta_{\regvec}=0$. We call such a quiver \emph{balanced}.

The face equations also imply
\[
 2 f_{\dv}(B)=\sum_\alpha r_\alpha
 \operatorname{Tr}\big(B_\alpha(\partial_\alpha W)(B)\big).
\]
Thus every critical value is zero. The same identity holds for the cyclic potentials below with every charge equal to $2/3$.

\paragraph{Perfect matchings.}\label{par:matching}
Regard an arrow indicator $P:Q_1\to\{0,1\}$ as an integral cellular $1$-cochain. Define
\begin{equation}\label{eq:polygon}
 \mathcal P_{\rm all}=\left\{P:\sum_{\alpha\in f}P(\alpha)=1
 \text{ for every face }f\right\},\qquad
 \Delta_Q=\operatorname{conv}\{[P-P_0]:P\in\mathcal P_{\rm all}\}
\end{equation}
for a fixed $P_0\in\mathcal P_{\rm all}$. The elements $P$ are the \emph{perfect matchings}. Their differences sum to zero around each face, so the \emph{matching polygon} $\Delta_Q$ lies in $H^1(\mathbb T^2,\mathbb R)$ with lattice $H^1(\mathbb T^2,\Z)$. It is well defined up to translation. For an integral $1$-cycle $\gamma=\sum_\alpha n_\alpha\alpha$, put $\deg_P(\gamma)=\sum_\alpha n_\alpha P(\alpha)$. Only differences of degrees have to be invariant under homology.

\begin{theorem}\label{thm:transfer}
Let $(Q,W)$ come from a consistent torus dimer with no loops and $|Q_0|\ge3$. Assume that
\begin{equation}\label{eq:test}
 \begin{gathered}
 \text{for each }S\subsetneq Q_0,\quad |S|\ge2,\quad\text{and each }m\ge1,\\
 \text{there exists }\tau\text{ admissible for }m\one_S
 \text{ with }\operatorname{Rep}_{m\one_S}(J)^{\tau\text{-ss}}=\varnothing .
 \end{gathered}
\end{equation}
Then
\[
 \Omega_*(\dv;y)=0
 \quad\text{if}\quad
 \dv\ne0,\quad \dv\notin\{\basisvec i:i\in Q_0\}\cup\{n\regvec:n\ge1\}.
\]
\end{theorem}

We prove Theorem~\ref{thm:transfer} in Sections~\ref{sec:common} and~\ref{sec:reduction}. Suppose $M$ is semistable and compare it to the universal thin representation on a crepant resolution. When $\theta_{\dv}\ne0$, a section of the determinant line forces a semi-invariant to vanish at a point where it was chosen to be nonzero. When $\theta_{\dv}=0$, the determinant line is trivial. We use~\eqref{eq:test} to show that the complex corresponding to $M$ on the resolution has finite support, which forces all $d_i$ to be equal. In each application a single argument for $S$ works for every $m$.

\subsection{The cyclic McKay spectrum}
\begin{theorem}\label{thm:cyclic}
Let $N\ge3$. A generator $\omega$ of $\mu_N$ acts on $\C^3$ by $\operatorname{diag}(\omega,\omega,\omega^{-2})$. With inverse pullback on functions and vertex $i\in\Z/N\Z$ corresponding to the character $\omega\mapsto\omega^{-i}$, the arrows are $a_i,b_i:i\to i+1$ and $c_i:i\to i-2$. For this McKay quiver with potential~\eqref{eq:cyclic-W}, put
\begin{equation*}
 D_N(y)=-y^3-\lfloor N/2\rfloor\,y-\lfloor(N-1)/2\rfloor\,y^{-1}.
\end{equation*}
For even $N$, let $\parvec_\epsilon=\one_{S_\epsilon}$, where $S_\epsilon=\{i\in Q_0:i\equiv\epsilon\pmod 2\}$ for $\epsilon=0,1$. For every nonzero dimension vector $\dv$,
\begin{equation*}
 \Omega_*(\dv;y)=
 \begin{cases}
 1 & \dv=\basisvec{i},\\
 D_N(y) & \dv=n\regvec,\quad n\ge1,\\
 -y & N\text{ even},\quad \dv=k\regvec+\parvec_\epsilon,\quad k\ge0,\ \epsilon\in\{0,1\},\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation*}
\end{theorem}

\subsection{The three families indexed by \texorpdfstring{$(p,q)$}{(p,q)}}\label{sec:families}
Fix integers $0<q<p$. We impose no coprimality condition. We specify the choices of quiver and potential in each family by the following index sets, with the signed cycles given in Sections~\ref{sec:cells}, \ref{sec:split} and~\ref{sec:hex}.
\begin{equation}\label{eq:parameters}
 \begin{aligned}
 \mathcal Y_{p,q}&=\left\{\kappa\in\{0,1\}^{\Z/p\Z}:\sum_j\kappa_j=q\right\},\\
 \mathcal X_{p,q}&=\{(\kappa,j):\kappa\in\mathcal Y_{p,q},\
          j\in\Z/p\Z,\ (\kappa_j,\kappa_{j+1})=(1,0)\},\\
 \mathcal Z_{p,q}&=\{\mathsf O^\alpha\mathsf H\mathsf O^\beta
             \mathsf D^{p-q}\mathsf U:\alpha,\beta\in\Z_{\ge0},\ \alpha+\beta=2q-2\}.
 \end{aligned}
\end{equation}
For $Y^{p,q}$ arrange $p$ vertex pairs in cyclic order. The gap after pair $j$ is ordinary for $\kappa_j=1$ and an impurity for $\kappa_j=0$. The \emph{standard} phases use the single-impurity rule~\cite[\S3.1]{BF} at every impurity gap. Phases with double impurities have different local quivers~\cite{BHK}. For a \emph{split} phase of $X^{p,q}$, split the first vertex of pair $j+1$ at the indicated pair of gaps as in~\cite[\S3.2]{HKW}. For $Z^{p,q}$ the letters record uncut hexagons, the horizontal cut and the two directions of diagonal cut in the construction of Oota and Yasui~\cite[\S2]{OY}. The position of $\mathsf H$ is significant. Even for $Z^{3,2}$ the three positions give distinct distributions of face lengths.

We also consider individual phases indexed by model number and phase number in~\cite[\S\S5.1--5.2, 6.1--6.2]{Seong}. With $I_a=\{1,\ldots,a\}$, the lists are
\[
 \mathcal A_X=(\{25\}\times I_{5})\cup(\{26\}\times I_{3}),\qquad
 \mathcal A_Z=\{41,42\}\times I_{13}.
\]
These models have $(p,q)=(3,1)$ or $(3,2)$. We identify each index with the corresponding signed potential in Section~\ref{sec:atlas}. The lists overlap the preceding families. We make no assumption of invariance under a change of phase.

\begin{theorem}\label{thm:spectrum}
For each $(Q,W)$ indexed by~\eqref{eq:parameters} or by $\mathcal A_X\cup\mathcal A_Z$, define $D_Q(y)$ by
\[
 D_Q(y)=
 \begin{cases}
 -y^3-py-(p-1)y^{-1} & \text{standard }Y^{p,q},\quad 0<q<p,\\
 -y^3-(p+1)y-(p-1)y^{-1} & \text{split }X^{p,q},\quad 0<q<p,\\
 -y^3-(p+2)y-(p-1)y^{-1} & \text{horizontal cut }Z^{p,q},\quad 0<q<p,\\
 -y^3-4y-2y^{-1} & Q\in\mathcal A_X,\\
 -y^3-5y-2y^{-1} & Q\in\mathcal A_Z .
 \end{cases}
\]
For every nonzero dimension vector $\dv$,
\[
  \Omega_*(\dv;y)=
  \begin{cases}
  1 & \dv=\basisvec{i},\\
  D_Q(y) & \dv=n\regvec,\quad n\ge1,\\
  0 & \text{otherwise}.
  \end{cases}
\]
\end{theorem}

At $N=2p$ the all-ordinary word recovers the cyclic McKay quiver. Introducing single impurities leaves $D_{2p}(y)$ unchanged and eliminates the two alternating families. Each passage from $Y^{p,q}$ to $X^{p,q}$ and then to $Z^{p,q}$ adds one boundary point to the matching polygon and subtracts $y$ from the diagonal polynomial. We prove the two spectra in Section~\ref{sec:bps}, using the cyclic calculation in Section~\ref{sec:cyclic} and the support calculations in Sections~\ref{sec:cells}--\ref{sec:hex}.

Theorem~\ref{thm:cyclic} proves Conjecture~6.11 of Mozgovoy and Pioline, and the $Y^{3,2}$ case of Theorem~\ref{thm:spectrum} proves their Conjecture~6.9~\cite[(6.64), (6.68)]{MP}. For $N=3$ the crepant resolution is $K_{\mathbb P^2}$ and the spectrum was proved in~\cite[Theorem~1]{BDLP}. The vanishing in Theorem~\ref{thm:spectrum} gives the refined specialization of Descombes's Conjecture~3.9~\cite{Des} for the stated noncyclic models. Indeed, their polygons have primitive edges, so the edge contribution in~\cite[(3.48)]{Des} is empty.

\section{The determinant on the thin moduli space}\label{sec:common}
Let $J$ be a quiver algebra over $\C$ with balanced quiver $Q$, meaning that at each vertex the numbers of incoming and outgoing arrows agree, counting multiplicities. Put $n_Q=|Q_0|$. We compare two stability weights to control the determinant of a relative Ext complex. The next section uses it also when the determinant line is trivial.

\subsection{Thin representations and their Ext complexes}\label{sec:hyp}
Write $X=\Spec Z(J)$. We impose four hypotheses. Write $\operatorname{RHom}$ for derived Hom. We normalize the universal family by trivializing its line at one fixed vertex.
\begin{enumerate}
\item\label{hyp:thin} $X$ is a normal integral affine threefold. For every generic rational weight $\sigma\in\regvec^\perp$, the moduli space $\thinmod$ of $\sigma$-stable thin representations is a smooth integral threefold with universal family $\univfam$. The central-character map $\pi:\thinmod\to X$ is projective and birational. Write $\mathcal R_i$ for the vertex line bundle of $\univfam$ at $i\in Q_0$, and $\univfam_x$ for its fiber at $x\in\thinmod$. A weight in $\regvec^\perp$ is generic if it is nonzero on $\one_S$ for every nonempty proper subset $S\subset Q_0$.
\item\label{hyp:wall} At a general point of a single wall in the closure of the chamber of $\sigma$, the change-of-stability morphism from $\thinmod$ to the moduli of polystable classes has fibers of dimension at most one. We use the quiver GIT chamber decomposition, whose walls lie in the hyperplanes defined by the proper nonzero subvectors of $\regvec$.
\item\label{hyp:ext} For each finite-dimensional $J$-module $M$, there is a complex of vector bundles $K^\bullet$ on $\thinmod$, in degrees zero through three, whose fiber at $x$ represents $\operatorname{RHom}_J(M,\univfam_x)$. The third cohomology of the fiber is $\Hom_J(\univfam_x,M)^*$. For an integral weight $\chi\in\regvec^\perp$ define $L_\chi$ as below. With $\det K^\bullet=\bigotimes_{j=0}^3(\det K^j)^{(-1)^j}$, the determinant is, up to a constant line,
\begin{equation}\label{eq:line}
 \det K^\bullet=L_{-\theta_{\dv}},\qquad
 L_\chi=\bigotimes_{i\in Q_0}\mathcal R_i^{\chi(\basisvec{i})},\qquad
 \dv=\dimvec M .
\end{equation}
\item\label{hyp:family} There is an affine space $V$, a morphism $\rho:V\to X$ and a family of thin representations on $V$ with fixed vertex frames. On an open set $V^\circ\subset V$ with complement of codimension at least two, the family consists of simple representations, with central character $\rho(v)$ at $v\in V^\circ$. The inverse image under $\rho$ of every finite subset of $X$ has codimension at least two in $V$. At some $v_0\in V$ all arrow maps vanish.
\end{enumerate}
Balance gives $\theta_{\dv}(\regvec)=0$, so a common line bundle twist of the vertex line bundles leaves~\eqref{eq:line} invariant. The central support $Z_M=V(\operatorname{Ann}_{Z(J)}M)\subset X$ is finite, since the image of the center in $\operatorname{End}_{\C}M$ is finite-dimensional. If $\pi(x)$ lies outside this support, a central element acts nilpotently on $M$ and invertibly on $\univfam_x$. The two induced actions on each Ext group agree, so all these groups vanish. Thus $K^\bullet$ is generically acyclic. Its determinant has a canonical rational section once the constant line in~\eqref{eq:line} is trivialized.

\begin{lemma}\label{lem:det}
Let $M$ have dimension vector $\dv$. If the locus
\[
 H_M=\{x\in\thinmod:\Hom_J(M,\univfam_x)\ne0\ \text{or}\ \Hom_J(\univfam_x,M)\ne0\}
\]
is contained in a closed subset of codimension at least two, the rational determinant section extends over $\thinmod$. If in addition $\theta_{\dv}\ne0$ and every $\univfam_x$ is $\theta_{\dv}$-semistable, such a containment is impossible.
\end{lemma}
\begin{proof}
Outside the given closed set the first differential is fiberwise injective and the last is fiberwise surjective. Write $d^j:K^j\to K^{j+1}$ for the differentials. The complex reduces in degrees one and two to
\[
 \bar d^1:\operatorname{coker}d^0\longrightarrow\ker d^2,\qquad
 \det(\bar d^1)\in
 (\det\operatorname{coker}d^0)^\vee\otimes\det\ker d^2
 \simeq \det K^\bullet .
\]
Both bundles have the same rank by generic acyclicity. This determinant is regular and gives the acyclic trivialization on the exact locus. Normality extends the resulting section $s_M$ over $\thinmod$.

The simple family $F$ on $V^\circ$ is stable for every thin weight and induces $p:V^\circ\to\thinmod$. By universality $p^*\mathcal R_i\simeq F_i\otimes B$ with a single line bundle $B$ independent of $i$. Since $\theta_{\dv}(\regvec)=0$, the factors of $B$ cancel in $p^*L_{-\theta_{\dv}}$. In the given vertex frames the pullback of $s_M$ is a regular function on $V^\circ$, nonvanishing away from the inverse image of the central support of $M$. It extends to a polynomial on $V$. The two codimension assumptions in hypothesis~\ref{hyp:family} imply that its zero set has codimension at least two. A nonzero polynomial on affine space with this property is a nonzero constant.

Set $o=\rho(v_0)$ and choose $x_0\in\pi^{-1}(o)$, which exists by properness and birationality. Suppose $\theta_{\dv}\ne0$ and $\univfam_{x_0}$ is $\theta_{\dv}$-semistable. We construct the semi-invariant in King's criterion~\cite[\S2]{King} directly, so that the sign and the use of the ordinary algebra are explicit.

Let $D$ be the set of nonzero arrows at $x_0$ and let $w_\alpha=\basisvec{t(\alpha)}^*-\basisvec{s(\alpha)}^*$ in the dual vertex basis. If $z\in\mathbb R^{Q_0}$ satisfies $w_\alpha(z)\ge0$ for all $\alpha\in D$, each superlevel set of $z$ supports a submodule of $\univfam_{x_0}$. Writing the distinct levels as $\lambda_1<\cdots<\lambda_b$, we have
\[
 z=\lambda_1\regvec+\sum_{j=2}^b(\lambda_j-\lambda_{j-1})
           \one_{\{i:z_i\ge\lambda_j\}},
 \qquad -\theta_{\dv}(z)\ge0.
\]
By duality of rational polyhedral cones, after clearing denominators we obtain
\[
 -k\theta_{\dv}=\sum_{\alpha\in D}n_\alpha w_\alpha,\qquad
 k\in\Z_{>0},\quad n_\alpha\in\Z_{\ge0}.
\]
Thus $f(B)=\prod_{\alpha\in D}B_\alpha^{n_\alpha}$ is nonzero at $x_0$. Under~\eqref{eq:rep} it transforms by $\prod_i g_i^{-k\theta_{\dv}(\basisvec i)}$, so it defines a section of $L_{-\theta_{\dv}}^k$. The quotient $f/s_M^k$ is regular over the complement of the finite central support in $X$. Since $\pi_*\mathcal O_{\thinmod}=\mathcal O_X$, it descends there and extends by normality to $g\in\mathcal O(X)$. Thus $f=(\pi^*g)s_M^k$ on $\thinmod$.

In the frames over $V^\circ$, the value of $f$ is a nonzero constant multiple of $g\circ\rho$. Both expressions extend regularly to $V$. At $v_0$ the zero arrow tuple is fixed by the full vertex torus. As the character of $f$ is nontrivial, $f$ vanishes there and $g(o)=0$. The equality of sections now gives $f(\univfam_{x_0})=0$, a contradiction.
\end{proof}

\subsection{The comparison weights}\label{sec:compare}
We compare submodules of $M$ and quotients of a thin representation using two weights, one for each dimension vector.

\begin{lemma}\label{lem:locus}
Suppose that $\dv$ has at least three distinct entries, or that all entries are positive and take exactly two distinct values. There exist an admissible rational weight $\tau$ for $\dv$ and a generic rational weight $\sigma$ for $\regvec$ such that every $\univfam_x$ is $\theta_{\dv}$-semistable. For every $\tau$-semistable module $M$ of dimension vector $\dv$, $H_M$ is contained in a finite set in the first case and in a closed subset of dimension at most one in the second.
\end{lemma}
\begin{proof}
Put $\Pi=\operatorname{span}_{\mathbb R}\{\dv,\regvec\}$. Skew-symmetry and balance give $\theta_{\dv}\in \Pi^\perp$. Choose a general rational weight $\eta\in \Pi^\perp$ sufficiently close to $\theta_{\dv}$ to preserve all its nonzero signs on the integer boxes $[0,\dv]_{\mathbb Z}$ and $[0,\regvec]_{\mathbb Z}$. Avoid the finitely many hyperplanes $\uv^\perp$ from these boxes for $\uv\notin\Pi$. In particular every subvector of $\regvec$ with $\eta$-weight zero lies in $\Pi$.

Take a rational weight $\tau\in\dv^\perp$ close to $\eta$ with $\tau(\regvec)<0$, and set
\[
 \sigma=\tau-\frac{\tau(\regvec)}{n_Q}\,\ell .
\]
Since $\ell(\regvec)=n_Q$, this gives $\sigma(\regvec)=0$. The centering map $\dv^\perp\to\regvec^\perp$ is an isomorphism. Its kernel is contained in $\mathbb R\ell$, and $\ell(\dv)>0$. Since $\dv$ is nonconstant, $\tau(\regvec)<0$ defines a nonempty half-space in $\dv^\perp$. Avoiding finitely many hyperplanes gives $\tau$ admissible and $\sigma$ generic, preserving all nonzero $\eta$-signs on the respective boxes. Every $\sigma$-stable thin representation is therefore $\eta$- and $\theta_{\dv}$-semistable, and $M$ is $\eta$-semistable.

Centering shifts all slopes by the same constant, so $\univfam_x$ is slope-stable with respect to $\mu_\tau$ and has negative slope. The module $M$ is slope-semistable with respect to $\mu_\tau$ and has slope zero. Hence $\Hom_J(M,\univfam_x)=0$. The image of a nonzero map $\univfam_x\to M$ has $\eta$-weight zero, being a quotient and a submodule of $\eta$-semistable modules of weight zero. Its dimension vector is a nonzero subvector of $\regvec$ in $\Pi$. If $\dv$ has at least three distinct entries, then $a\regvec+b\dv$ has at least three distinct entries for $b\ne0$. The only possible image dimension vector is therefore $\regvec$.

In the two-value case write $\dv=t\regvec+m\one_S$, where $t,m>0$ and $S$ consists of the vertices with the larger entry. Write $S^c=Q_0\setminus S$. The only other possible image dimension vectors are $\one_S$ and $\one_{S^c}$. The first has positive $\tau$-weight, since $\tau(\one_S)=-(t/m)\tau(\regvec)>0$, so it cannot occur for a submodule of $M$. The second has slope
\[
 \mu_\tau(\one_{S^c})
   =\frac{\tau(\regvec)-\tau(\one_S)}{|S^c|}
   <\frac{\tau(\regvec)}{n_Q}
   =\mu_\tau(\regvec).
\]
This is too small for a quotient of $\univfam_x$. Thus every nonzero map $\univfam_x\to M$ is injective.

This inclusion is a subobject in the finite-length category of $\eta$-semistable modules of weight zero. Its quotient also has weight zero and is semistable by taking preimages in $M$. Hence the stable factors of $\univfam_x$ form a submultiset of the fixed multiset of factors of $M$. Only finitely many polystable classes can occur. With at least three distinct entries, $\eta$ is already generic for $\regvec$, so $\univfam_x$ is $\eta$-stable and these classes give finitely many points. With two values, $(1-u)\eta+u\sigma$ has the signs of $\sigma$ on every nonzero proper subvector of $\regvec$ for $0<u\le1$. Thus $\eta$ lies in the closure of its chamber. The only possible wall hyperplane through $\eta$ is defined by $\one_S$ or, equivalently, $\one_{S^c}$ in $\regvec^\perp$. The map to the moduli at $\eta$ has point fibers in a chamber and fibers of dimension at most one on a single wall by hypothesis~\ref{hyp:wall}. The inverse image of the finite set of polystable classes gives the asserted bound.
\end{proof}

\begin{proposition}\label{thm:criterion}
Under hypotheses~\ref{hyp:thin}--\ref{hyp:family}, suppose $\theta_{\dv}\ne0$. If $\dv$ has at least three distinct entries or has full support and exactly two distinct entries, the semistable locus with dimension vector $\dv$ is empty for some admissible rational weight. In particular $\Omega_*(\dv;y)=0$ for quivers with potential whose perturbation-independent attractor stack coefficients satisfy~\eqref{eq:ray}.
\end{proposition}
\begin{proof}
For the weights of Lemma~\ref{lem:locus}, a $\tau$-semistable module would have $H_M$ contained in codimension at least two, contrary to Lemma~\ref{lem:det}. The hypotheses on the entries and the nonvanishing of the attractor weight hold at every positive integral dimension vector on the same ray. All corresponding stack coefficients vanish, so~\eqref{eq:ray} has trivial plethystic logarithm.
\end{proof}
\section{Reduction to proper supports}\label{sec:reduction}
We prove Theorem~\ref{thm:transfer}. We first verify the four hypotheses of Section~\ref{sec:common} and then address the case of a trivial determinant line.

\subsection{Why the geometric hypotheses hold}
The positive charges in~\eqref{eq:R} imply algebraic consistency and cancellation~\cite[Theorem~10.1]{Bock}. The center is the coordinate ring of a normal affine toric threefold $X$. Projection to each vertex corner identifies $Z(J)$ with $\varepsilon_i J\varepsilon_i$, where $\varepsilon_i$ is the vertex idempotent. For generic rational $\sigma$ the thin moduli space is a smooth fine crepant resolution, projective over $X$~\cite[Proposition~2.2, Theorems~2.3, 2.5 and Remarks~2.4, 2.6]{BCQ}. In both~\cite{BCQ} and~\cite{IU} the stability parameter is $-\sigma$ in our convention. The single-wall contraction to the normalized image has type 0, I or III~\cite[Lemmas~9.1, 10.5]{IU}. It is an isomorphism, contracts curves, or contracts a ruled divisor onto a curve, respectively. The normalization is finite, so the fiber dimension bound survives composition. This gives hypotheses~\ref{hyp:thin} and~\ref{hyp:wall}.

For hypothesis~\ref{hyp:ext}, tensor the augmented dimer bimodule resolution~\cite[(7.2), Theorems~7.3, 7.7]{Broom} on the right with $M$. This preserves exactness, since the augmented resolution splits as a complex of right $J$-modules. Applying $\Hom_J(-,\univfam)$ gives a complex whose terms are
\begin{equation}\label{eq:terms}
 \begin{aligned}
 K^0=K^3&=\bigoplus_i M_i^*\otimes\mathcal R_i,\\
 K^1&=\bigoplus_{\alpha:i\to j} M_i^*\otimes\mathcal R_j,\qquad
 K^2=\bigoplus_{\alpha:i\to j} M_j^*\otimes\mathcal R_i .
 \end{aligned}
\end{equation}
The exponent at $\mathcal R_i$ is $\sum_{s(\alpha)=i}d_{t(\alpha)}-\sum_{t(\alpha)=i}d_{s(\alpha)}=-\theta_{\dv}(\basisvec i)$. Calabi--Yau duality identifies the third cohomology with $\Hom_J(\univfam_x,M)^*$ at each fiber.

Call a perfect matching simple if deleting its arrows leaves a strongly connected directed graph. The charges $r_\alpha/2$ form a strictly positive fractional perfect matching on the dual bipartite graph. By integrality of the bipartite matching polytope it is a convex combination of perfect matchings. Hence every arrow lies in some matching, which is the nondegeneracy condition. By cancellation, the set $\mathcal P$ of simple matchings already covers every arrow~\cite[Theorem~1.1, (1)$\Rightarrow$(8)]{Beil}. On $V=\mathbb A^{\mathcal P}$ put
\[
 F_\alpha(x)=\prod_{\substack{P\in\mathcal P\\ \alpha\in P}}x_P .
\]
Each face evaluates to $\prod_P x_P$, so the two complementary paths at each arrow agree as monomials. All arrows vanish at the origin. If at most one coordinate vanishes, the remaining nonzero arrows are strongly connected, making $F(x)$ simple. The central evaluations at different vertices agree on this dense open set, hence everywhere, and define $\rho:V\to X$.

For any $P$, strong connectivity and $n_Q\ge3$ give a positive-length cycle avoiding $P$. Its monomial is nonconstant by coverage and has $x_P$-exponent zero. It and a face monomial are evaluations of central elements by the corner identification. Their exponents are independent, so fibers on the dense torus have codimension at least two. On the coordinate divisor $x_P=0$ the first monomial is still nonconstant. Thus no divisor maps to a point, proving hypothesis~\ref{hyp:family}.

\subsection{Two values in the radical}
\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
On a single vertex the loopless quiver gives the quantum dilogarithm $\Exp(T/(y^{-1}-y))$~\cite[Example~2.7]{MP}, contributing only at $\basisvec i$. The assumption deals with equal multiplicities on every other proper support. Consider a remaining nonconstant $\dv$. It has at least three distinct entries or has full support and two values. Proposition~\ref{thm:criterion} applies if $\theta_{\dv}\ne0$.

Suppose $\theta_{\dv}=0$. We will choose the comparison weights of Lemma~\ref{lem:locus} so that $H_M$ is finite for any putative semistable $M$. The lemma already gives this for three or more values. Otherwise write
\[
 \dv=t\regvec+m\one_S,\quad t,m\ge1,\qquad
 \Pi^\perp=\{\eta:\eta(\one_S)=\eta(\one_{S^c})=0\}.
\]
Here $\Pi=\operatorname{span}_{\mathbb R}\{\dv,\regvec\}$. Take $T$ to be the larger of $S,S^c$, breaking ties arbitrarily. Then $|T|\ge2$ and $\theta_{\one_T}=0$ by balance. The hypothesis at multiplicity one gives a weight for which there is no semistable representation of dimension vector $\one_T$. Its restriction to $T$ lies in an open chamber of the sum-zero space on $T$ with the same property, since only signs on proper subsets of $T$ matter.

Extend this chamber by arbitrary sum-zero weights on $T^c$. The resulting set is open in $\Pi^\perp$, and positive rescaling brings it arbitrarily close to zero. Choose rational $\eta$ there avoiding all the hyperplanes indexed by vectors outside $\Pi$ used in Lemma~\ref{lem:locus}. A strictly $\eta$-semistable thin representation would have a nonzero proper submodule of weight zero. Its dimension vector and that of its quotient would be $\one_S$ and $\one_{S^c}$ in some order. Both would be semistable, contradicting the choice on $T$. Hence all the thin representations in the comparison are $\eta$-stable. The fixed Jordan--Hölder multiset in Lemma~\ref{lem:locus} now yields a finite set $H_M$ also in this case.

By Lemma~\ref{lem:det} the determinant section is regular. Its line is trivial because $\theta_{\dv}=0$. The section descends to a regular function on $X$, nonzero outside the finite central support of $M$. Its zero locus must be empty, since any nonempty zero locus of a nonzero function on an integral affine threefold has a component of codimension one. Off $H_M$ the remaining square map in the proof of Lemma~\ref{lem:det} is therefore invertible. Thus $\operatorname{RHom}_J(M,\univfam_x)=0$ for $x\notin H_M$.

We spell out the module convention for the derived equivalence. The tautological bundle $\mathcal R=\bigoplus_i\mathcal R_i$ is tilting with endomorphism algebra $J$~\cite[Theorem~2.5]{BCQ}. Perfect duality on the smooth threefold preserves generation and the vanishing of higher self-Ext. Hence $\mathcal R^\vee$ is tilting with endomorphism algebra $J^{\rm op}$. The functor
\[
 \Phi=\operatorname{RHom}_{\thinmod}(\mathcal R^\vee,-):
 \operatorname{Perf}(\thinmod)\longrightarrow \operatorname{Perf}(J)
\]
therefore gives an equivalence with perfect complexes of left $J$-modules. The tensor construction giving~\eqref{eq:terms} resolves each finite-dimensional $M$ by finitely generated projectives, so $M$ lies in this category. The $i$th component of $\Phi(\mathcal O_x)$ is $\mathcal R_i|_x$, and dual precomposition gives the original arrow maps. Thus $\Phi(\mathcal O_x)=\univfam_x$.

Take $D=\Phi^{-1}(M)$. Then $\operatorname{RHom}(D,\mathcal O_x)=0$ for $x\notin H_M$. As $D$ is perfect, derived Nakayama implies that its cohomology sheaves are supported on the finite set $H_M$. Such sheaves have no higher cohomology, and tensoring with a line bundle preserves their lengths. Taking Euler characteristics yields
\[
 d_i=\chi\bigl(\operatorname{RHom}_{\thinmod}(\mathcal R_i^\vee,D)\bigr)
     =\sum_k(-1)^k\operatorname{length}\mathcal H^k(D).
\]
This is independent of $i$, a contradiction. The argument applies to every positive integral vector on the same ray, so~\eqref{eq:ray} proves the assertion.
\end{proof}

\subsection{A support test valid at every multiplicity}\label{sec:pivot}
The rest of the paper uses the following elementary test for~\eqref{eq:test}. The support and the signed cycles determine the test for all multiplicities at once.

Fix a proper support $S$ of size $h\ge2$, choose a pivot $j\in S$ and put
\[
 w_i=\theta_{\one_S}(\basisvec i),\qquad
 \xi_i=1-h[i=j],\qquad \beta_i=h w_i+\lambda \xi_i\qquad(i\in S),
\]
where $\lambda\in\{1,-1\}$ and brackets denote the indicator of a condition. Write $w(\uv)=\sum_{i\in S} w_i u_i$, $w(T)=w(\one_T)$ and $\beta(T)=\sum_{i\in T}\beta_i$ for $T\subseteq S$. Then $\beta(S)=0$. For $\varnothing\ne T\subsetneq S$ the correction $\lambda(|T|-h[j\in T])$ is nonzero and has absolute value less than $h$. Thus $\beta(T)\ne0$, with $\operatorname{sgn}\beta(T)=\operatorname{sgn}w(T)$ whenever $w(T)\ne0$.

For every $m\ge1$ we can choose an admissible $\tau$ for $\dv=m\one_S$ with these signs on all proper nonempty $T\subset S$. Start with $\theta_{\dv}$ and add $\epsilon\lambda \xi_i$ on $S$, leaving the other coordinates fixed. This preserves the sum on $S$. Take $\epsilon>0$ small enough to preserve all nonzero attractor signs on the finite box for $\dv$, then make a generic perturbation in $\dv^\perp$ preserving these signs and the sign of $\lambda \xi(\uv)$ on every box vector with $\theta_{\dv}(\uv)=0$ and $\xi(\uv)=\sum_{i\in S}\xi_i u_i\ne0$. This construction uses the same list of subset signs at every multiplicity.

\begin{lemma}\label{lem:pivot}
Start with the internal arrows $E_0=\{\alpha:s(\alpha),t(\alpha)\in S\}$ and no marked arrows. At any stage let $E$ be the retained arrows and let
\[
 \operatorname{out}_E(T)=\{\alpha\in E:s(\alpha)\in T,\ t(\alpha)\notin T\},\qquad
 \operatorname{in}_E(T)=\operatorname{out}_E(S\setminus T).
\]
Keep $w$ and $\beta$ fixed at their initial values. For the weight $\tau$ chosen above, the following operations either rule out semistability or preserve the assertions that discarded maps are zero and marked maps are isomorphisms.
\begin{enumerate}
\item If some nonempty proper $T\subset S$ with $\beta(T)>0$ has no retained arrow leaving $T$, stop. The full vertex spaces on $T$ form a positive-weight submodule.
\item At any $i$ with $\beta_i>0$ mark the unique retained outgoing arrow if there is just one. At any $i$ with $\beta_i<0$ do the same for the incoming arrows. In the first case a line in a nonzero kernel gives a positive-weight simple submodule, and in the second a one-dimensional quotient of a nonzero cokernel gives a negative-weight simple quotient. The maps are square of size $m$, so each marked arrow is invertible.
\item For every relation $p=q$ obtained by deleting the same arrow from its two incident faces, try both orders of the paths. If $p$ uses a discarded arrow and $q$ consists entirely of marked arrows, stop by contradiction. If $p$ uses a discarded arrow and $q$ consists of retained arrows with exactly one unmarked factor, that factor is zero by cancellation. Discard all such factors simultaneously, keeping the marks. Repeat if any arrow was discarded.
\end{enumerate}
\end{lemma}
\begin{proof}
The assertions hold at initialization. In step 1 a set with $\operatorname{out}_E(T)=\varnothing$ has submodule weight $m\tau(\one_T)$, of sign $\beta(T)$. Step 2 uses~\eqref{eq:ss} for submodules and quotients as indicated. In step 3 the zero path has zero composite, whereas the other composite is either invertible or has the form $A M_\alpha B$ with $A,B$ invertible. These implications prove the assertions by induction. Each repetition removes at least one retained arrow.
\end{proof}

If no step applies, the test is inconclusive. A contradiction in step 1 or 3 excludes the entire ray, since the same subset signs can be realized for each $m$. We can equivalently test for a subset of negative weight with no retained entrance, by taking its complement. Different pivots and signs are tested separately, restarting with all internal arrows. Unless otherwise indicated we take $\lambda=1$ and, on numbered vertices, $j=\min S$.
\section{Cyclic quotients of type \texorpdfstring{$\frac1N(1,1,-2)$}{1/N(1,1,-2)}}\label{sec:cyclic}
The vertex set of the McKay quiver is $Q_0=\Z/N\Z$, where $N\ge3$. At each vertex $i$ it has two arrows $a_i,b_i:i\to i+1$ and one arrow $c_i:i\to i-2$. With right-to-left path composition its potential and attractor weight are
\begin{align}
 W&=\sum_i c_{i+2}(b_{i+1}a_i-a_{i+1}b_i),\label{eq:cyclic-W}\\
 \theta_{\dv}(\basisvec{i})&=2d_{i-1}+d_{i+2}-2d_{i+1}-d_{i-2}.\label{eq:cyclic-weight}
\end{align}
We verify the hypotheses of Proposition~\ref{thm:criterion} for this quiver and then determine the invariants at the remaining dimension vectors.

\subsection{The family of constellations}
Write $G=\mu_N=\langle g\rangle$, where $g$ acts on $\mathbb A^3$ by $\operatorname{diag}(\omega,\omega,\omega^{-2})$ for a primitive $N$th root $\omega$. On $R_3=\C[x_1,x_2,x_3]$ the action is by inverse pullback, so $g(x_j)=\omega^{-w_j}x_j$ with $(w_1,w_2,w_3)=(1,1,-2)$. Degree $i$ denotes the eigenspace of $g$ with eigenvalue $\omega^{-i}$. In the skew group algebra $R_3\rtimes G$, defined by $g f=g(f)g$ for $f\in R_3$, put
\begin{equation*}
 \varepsilon_i=\frac1N\sum_{a=0}^{N-1}\omega^{ia}g^a\,,
 \qquad \varepsilon_{i+w_j}x_j=x_j\varepsilon_i\,.
\end{equation*}
Identify the vertex idempotent at $i$ with $\varepsilon_i$ and send $(a_i,b_i,c_i)$ to $(x_1\varepsilon_i,x_2\varepsilon_i,x_3\varepsilon_i)$. The cyclic derivatives of~\eqref{eq:cyclic-W} impose precisely the commutations of the three variables in every degree. They allow us to order the variables in any path. The resulting monomials times $\varepsilon_i$ form a basis of $R_3\rtimes G$, proving $J\simeq R_3\rtimes G$. Commuting $\sum_{h\in G}f_h h$ with $R_3$ forces $f_h=0$ for $h\ne1$ by faithfulness of the action and integrality of $R_3$. Thus $Z(J)=R_3^G$, and $X=\mathbb A^3/G$ is a normal integral affine threefold.

A $G$-constellation is a $G$-equivariant $R_3$-module whose underlying $G$-representation is regular, equivalently a $J$-module of dimension vector $\regvec$. For every generic rational $\sigma\in\regvec^\perp$, the moduli space $\thinmod$ of $\sigma$-stable constellations is a smooth crepant resolution projective over $X$ and carries the universal family $\univfam$ with vertex line bundles $\mathcal R_i$~\cite[\S2, Theorem~2.5]{CI}. Craw and Ishii use the weight $-\sigma$ in our convention. At a general point of a single wall, consider the birational morphism from $\thinmod$ to the normalization of its wall image. A fiber of dimension at least two would contain a divisor contracted to a point. This is a type~II contraction, excluded for abelian $G\subset\mathrm{SL}_3(\C)$ by~\cite[Definitions~3.4--3.5, Proposition~3.8]{CI}. The normalization is finite, so the same fiber bound holds over the wall image.

To obtain the relative Ext complex, resolve the diagonal in $\mathbb A^3\times\mathbb A^3$ by the Koszul complex on the three coordinate differences. For a finite-dimensional module $M$ the resulting complex on $\thinmod$ has terms
\begin{equation*}
 K^k=\bigoplus_{\substack{I\subseteq\{1,2,3\}\\|I|=k}}\ \bigoplus_{i\in\Z/N\Z}
 M_i^*\otimes\mathcal R_{i+\sum_{j\in I}w_j},\qquad (w_1,w_2,w_3)=(1,1,-2).
\end{equation*}
Regard $\phi$ in the $I$-summand as a map $M\to\univfam$ of degree $\sum_{a\in I}w_a$. Its differential in the $I\cup\{j\}$-summand, $j\notin I$, is $(-1)^{|\{a\in I:a<j\}|}(x_j^{\univfam}\phi-\phi x_j^M)$, where the superscripts denote the respective actions. Taking degree-zero summands is exact, so the fiber at $x\in\thinmod$ computes $\Ext^{\bullet}_J(M,\univfam_x)$. The trace pairing and the invariant volume form identify its degree-three cohomology with $\Hom_J(\univfam_x,M)^*$. Degrees zero and three cancel in the determinant. The multiplicities of $\mathcal R_i$ in degrees one and two are respectively $2d_{i-1}+d_{i+2}$ and $2d_{i+1}+d_{i-2}$. Subtracting the degree-one multiplicity from the degree-two multiplicity gives $\det K^\bullet=L_{-\theta_{\dv}}$ with the alternating determinant convention. Outside the inverse image of the finite central support of $M$, disjoint supports give acyclicity.

For the family with fixed vertex bases take $\mathbb A^3$ itself. At $(u,v,w)$ let $F$ be the thin representation with arrow maps $F_{a_i}=u$, $F_{b_i}=v$ and $F_{c_i}=w$ in the chosen vertex frames. Invariant monomials act by evaluation at $(u,v,w)$, so the central-character map is the finite quotient $\rho:\mathbb A^3\to X$. At the origin all arrow maps vanish. Away from the origin for odd $N$, and away from the $w$-axis for even $N$, the resulting thin representation is simple. In fact $u\ne0$ or $v\ne0$ gives a directed forward cycle of nonzero arrow maps through every vertex. If only $w\ne0$, the backward step $-2$ also visits every vertex for odd $N$. The locus of simple representations thus contains an open set with complement of codimension at least two, and every finite set in $X$ has finite inverse image in this family.

Suppose $\theta_{\dv}\ne0$. Proposition~\ref{thm:criterion} gives an admissible weight with empty semistable locus if $\dv$ has at least three distinct entries, or if it has full support with exactly two distinct entries.

For $t^N=1$ the vector with coordinates $t^i$ is an eigenvector of the matrix of $\dv\mapsto\theta_{\dv}$ in the vertex basis and its dual. By~\eqref{eq:cyclic-weight} its eigenvalue is
\begin{equation*}
 2t^{-1}+t^2-2t-t^{-2}=t^{-2}(t-1)^3(t+1).
\end{equation*}
These Fourier vectors form a basis. Thus the kernel consists of the constant vectors for odd $N$ and of the vectors constant on each parity class for even $N$.

\subsection{Equal multiplicities on a proper support}\label{sec:boundary}
For $\theta_{\dv}\ne0$ the remaining case is $\dv=m\one_S$, where $m\ge1$ and $S\subsetneq Q_0$ is nonempty. Since $\tau(\one_S)=0$ for every admissible $\tau$, the strict inequality used in Lemma~\ref{lem:locus} to exclude an image of dimension vector $\one_S$ is unavailable. We use the Jacobian relations on $S$.

\begin{lemma}\label{lem:boundary}
Let $S\subsetneq Q_0$ contain at least two vertices, $m\ge1$, and $\dv=m\one_S$. If $\theta_{\dv}\ne0$, the semistable locus is empty for every admissible weight $\tau$.
\end{lemma}
\begin{proof}
Suppose $S$ contains consecutive vertices. Choose a maximal run of length $k\ge2$ beginning at $i$, and write $h_j=(\one_S)_j$. At the first vertex,
\[
 \theta_{\dv}(\basisvec{i})/m=-2+h_{i+2}-h_{i-2}<0 .
\]
If $M$ were $\tau$-semistable, the incoming maps would span $M_i$, since otherwise $M$ would have a simple quotient there of negative $\tau$-weight. The only possible incoming map from an occupied vertex is $M_{c_{i+2}}$. Hence $i+2\in S$, $k\ge3$, and $M_{c_{i+2}}:M_{i+2}\to M_i$ is an isomorphism. For $\gamma=a,b$, the Jacobian relation gives
\[
 M_{c_{i+2}}M_{\gamma_{i+1}}=M_{\gamma_{i-1}}M_{c_{i+1}}=0 ,
\]
since $i-1\notin S$. Thus $M_{a_{i+1}}$ and $M_{b_{i+1}}$ vanish. The third outgoing map at $i+1$, namely $M_{c_{i+1}}$, has zero target. Any line at $i+1$ therefore gives a submodule. If $k\ge4$, its attractor weight is $\theta_{\dv}(\basisvec{i+1})=m>0$. If $k=3$, then $i+3\notin S$ and
\[
 M_{\gamma_i}M_{c_{i+2}}=M_{c_{i+3}}M_{\gamma_{i+2}}=0 .
\]
All maps incident to $i+1$ now vanish. The summand supported at $i+1$ has dimension vector $m\basisvec{i+1}$ and nonzero $\tau$-weight by admissibility. Its nonzero complement has the opposite weight, so one of the two summands destabilizes. This concludes the case of consecutive vertices.

If $S$ has no adjacent vertices, the full subquiver on $S$ consists of arrows of the permutation $i\mapsto i-2$. Each component is a path, an isolated vertex, or an entire orbit of this permutation. An entire orbit would give full support for odd $N$. For even $N$ it would occupy a whole parity class, and the absence of adjacent vertices would exclude the other class, giving $\theta_{\dv}=0$. If a path contains an arrow, its terminal vertex $j$ satisfies $\theta_{\dv}(\basisvec{j})=m$, so every line there destabilizes. If every vertex is isolated, each vertex space is a direct summand of nonzero $\tau$-weight by admissibility. Since their weights sum to zero, one is positive.
\end{proof}

\subsection{Alternating dimension vectors at even order}\label{sec:even}
Write $N=2r$, so $r\ge2$. After a cyclic relabeling, every nonconstant dimension vector in the radical has the form
\begin{equation*}
 d_{2j}=mn_-,\qquad d_{2j+1}=mn_+,\qquad
 j\in\Z/r\Z,\quad m\ge1,\quad 0\le n_-<n_+,\quad \gcd(n_-,n_+)=1\,.
\end{equation*}
The variables $x_1,x_2$ interchange the two parities and $x_3$ preserves them. For a module $M$ write $\overline M$ for its restriction to $\C[x_1,x_2]$ with the parity grading
\begin{equation*}
 \overline M_\epsilon=\bigoplus_{j\in\Z/r\Z} M_{2j+\epsilon}\qquad(\epsilon=0,1)\,.
\end{equation*}
On a pair of parity dimensions $(u,v)$ use the weight $\lambda_{\mathrm{par}}$ and slope $\mu_{\mathrm{par}}$ given by
\begin{equation*}
 \lambda_{\mathrm{par}}(u,v)=n_+u-n_-v,\qquad
 \mu_{\mathrm{par}}(u,v)=\frac{\lambda_{\mathrm{par}}(u,v)}{u+v}\qquad(u+v>0)\,.
\end{equation*}
On the full grading we use the pullback $\lambda_{\mathrm{par}}(\uv)=\sum_j(n_+u_{2j}-n_-u_{2j+1})$, so $\lambda_{\mathrm{par}}(\dv)=0$. Since $\theta_{\dv}=0$, we may choose an admissible $\tau$ preserving every strict sign of $\lambda_{\mathrm{par}}$ on $[0,\dv]_{\mathbb Z}$.

For $k\ge0$ let $\mathcal P_k=\C[x_1,x_2]_k$ denote binary forms of total degree $k$ and put $\mathcal P_{-1}=0$. For $n\ge0$ let $R_n$ be the parity-graded module whose two maps from even to odd are multiplication by $x_1,x_2:\mathcal P_{n-1}\to\mathcal P_n$, with both maps from odd to even zero.

\begin{lemma}\label{lem:rigid}
With $\dv$ and $\tau$ as above, if $M$ of dimension vector $\dv$ is $\tau$-semistable, then $n_+=n_-+1$ and $\overline M\simeq R_{n_-}^{\oplus rm}$.
\end{lemma}
\begin{proof}
First, $M$ is $\lambda_{\mathrm{par}}$-semistable by the choice of $\tau$. We show that $\overline M$ is also semistable. Otherwise choose a nonzero parity-graded submodule $U$ of maximal slope and, among those, of maximal dimension. Such a choice exists since only finitely many dimension vectors occur. Its slope is positive. For any other submodule $U'$ of the same slope, the identity
\begin{equation*}
 \dimvec(U+U')+\dimvec(U\cap U')=\dimvec U+\dimvec U'
\end{equation*}
and the slope bound on $U\cap U'$ imply that $U+U'$ has maximal slope. Thus $U'\subseteq U$. Any nonzero image of $U$ under a parity-preserving module endomorphism of $\overline M$ has slope at least that of $U$, by applying the same bound to the kernel. This image lies in $U$, so in particular $x_3 U\subseteq U$. Each $h\in G$ rescales $x_1,x_2$ and preserves parity, hence $hU$ is again a submodule of maximal slope. It follows that $U$ is $G$-invariant, and therefore graded for the original $\Z/N\Z$-grading. We have obtained a positive-weight $J$-submodule of $M$, a contradiction.

For parity-graded $\C[x_1,x_2]$-modules $C,D$ of dimensions $(u,v),(u',v')$, take $\Hom$ and $\Ext$ in the graded category with degree-preserving maps. The two-variable Koszul complex has dimensions $uu'+vv'$, $2(uv'+vu')$, $uu'+vv'$ in degrees zero through two. Both variables change parity, so their determinant character is trivial. Dualizing the complex by the trace pairing gives
\begin{equation*}
 \sum_{k=0}^2(-1)^k\dim\Ext^k(C,D)=2(u-v)(u'-v'),\qquad
 \Ext^2(C,D)\simeq\Hom(D,C)^*\,.
\end{equation*}
A stable factor $C$ of $\overline M$ in the category of slope-zero semistable modules has dimension $(u,v)=a(n_-,n_+)$ for some integer $a\ge1$ by coprimality. Its endomorphism ring is $\C$, whence
\begin{equation*}
 2a^2(n_+-n_-)^2=2-\dim\Ext^1(C,C)\le2\,.
\end{equation*}
Consequently $a=1$, $n_+=n_-+1$ and $\Ext^1(C,C)=0$. Two nonisomorphic stable factors of these dimensions would have no maps in either direction, contradicting the positive Euler pairing.

Put $n=n_-$ and $R=R_n$. For $n=0$ the module $R$ is simple. Suppose $n>0$. For a nonzero $k$-dimensional $D\subset\mathcal P_{n-1}$, the sum $x_1D+x_2D$ has dimension at least $k+1$. Indeed, in a basis with distinct leading monomials, multiplying by $x_1$ and $x_2$ gives leading exponents in the union of a $k$-element set and its translate by one. Thus any proper submodule with $0<k<n$ has weight at most $(n+1)k-n(k+1)<0$. A submodule with full source has full target, and a nonzero submodule with zero source has negative weight. This proves stability.

The same Euler pairing argument applied to $C$ and $R$ gives $C\simeq R$. All extensions of copies of $R$ split since $\Ext^1(R,R)=0$, and the odd dimension of $\overline M$ gives the multiplicity $rm$.
\end{proof}

\phantomsection\label{par:pairs}Thus the reverse $x_1,x_2$ maps vanish on every such semistable module. With the full grading restored, the forward maps form disjoint Kronecker pairs
\begin{equation*}
 F_j=(F_{j,1},F_{j,2})=(M_{a_{2j}},M_{b_{2j}}): L_j\rightrightarrows K_j,\qquad
 L_j=M_{2j},\quad K_j=M_{2j+1}\,.
\end{equation*}
Each pair is a direct summand of $R_n^{\oplus rm}$ in the parity-graded category. Since $\operatorname{End}(R_n)=\C$, the corresponding idempotent acts on the multiplicity space alone. Comparing dimensions gives $F_j\simeq R_n^{\oplus m}$.

\begin{proposition}\label{prop:alternating}
Let $N=2r$ and let $\primvec$ be a dimension vector alternating between $n$ and $n+1$, where
$n\ge 0$. Then $\Omega_*(\primvec;y)=-y$, and
$\Omega_*(m\primvec;y)=0$ for every integer $m>1$.
\end{proposition}

\begin{proof}
Fix $m\ge1$ and write $\dv=m\primvec$. Relabel cyclically so that the even entry of $\primvec$ is $n$. Choose $\tau$ as in Lemma~\ref{lem:rigid}, with $(n_-,n_+)=(n,n+1)$. We will specify the perturbation after describing the critical locus. Throughout the proof $\mathrm{GL}_0$ denotes the trivial group.

\smallskip
\noindent\emph{The open orbit.}
By Lemma~\ref{lem:rigid} every semistable critical point has $F_j\simeq R_n^{\oplus m}$ for each $j$. Fix representatives on $L_j=\mathcal P_{n-1}\otimes B_j$ and $K_j=\mathcal P_n\otimes B_j$ with $B_j=\C^m$. Their stabilizer is $G'=\prod_{j\in\Z/r\Z}\mathrm{GL}(B_j)$. For each pair the orbit dimension is
\begin{equation*}
 m^2\bigl(n^2+(n+1)^2-1\bigr)=2m^2n(n+1)=\dim\Hom(L_j,K_j)^{\oplus2}\,.
\end{equation*}
Thus the tuples $(F_j)_j$ lie in a single open orbit. Let $\mathcal U\subset V_{\dv}$ be its inverse image under projection to the forward pairs. We may compute on $\mathcal U$ since vanishing cycles on the semistable open are supported on the critical locus.

With the $F_j$ fixed, write the remaining maps as
\begin{align*}
 (X_j,Y_j)&=(M_{a_{2j+1}},M_{b_{2j+1}})\in H_j:=\Hom(K_j,L_{j+1})^{\oplus2},\\
 (P_j,Q_j)&=(M_{c_{2j+2}},M_{c_{2j+3}})\in
 C_j:=\Hom(L_{j+1},L_j)\oplus\Hom(K_{j+1},K_j)\,.
\end{align*}
Identify $C_j^*$ with the space of pairs of maps in the opposite directions via the sum of trace pairings. Grouping the terms of~\eqref{eq:cyclic-W} with indices $2j$ and $2j+1$ gives
\begin{align*}
 \operatorname{Tr}W&=\sum_{j\in\Z/r\Z}\big\langle D_j(X_j,Y_j),(P_j,Q_j)\big\rangle,\\
 D_j\colon H_j&\longrightarrow C_j^*,\qquad
 (X,Y)\longmapsto\big(YF_{j,1}-XF_{j,2},\,F_{j+1,2}X-F_{j+1,1}Y\big)\,.
\end{align*}
Collecting the coefficients of $X,Y$ under the trace yields the transpose
\begin{equation*}
 D_j^*(P,Q)=\big(-F_{j,2}P+QF_{j+1,2},\,F_{j,1}P-QF_{j+1,1}\big)\,.
\end{equation*}
Thus $E_j:=\ker D_j^*$ consists of the pairs satisfying the two commutative squares of Figure~\ref{fig:cyclic-pairs}. In particular,
\begin{equation*}
 E_j=\Hom(F_{j+1},F_j)\simeq\Hom(B_{j+1},B_j),\qquad
 \dim E_j=m^2=\dim C_j-\dim H_j\,.
\end{equation*}
It follows that $D_j^*$ is surjective.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
  \node[vertex] (U1) at (0,1.65) {$L_{j+1}$};
  \node[vertex] (V1) at (3.65,1.65) {$K_{j+1}$};
  \node[vertex] (U0) at (0,0) {$L_j$};
  \node[vertex] (V0) at (3.65,0) {$K_j$};
  \draw[arrow] (U1) to[bend left=8] node[map,above] {$F_{j+1,1}$} (V1);
  \draw[arrow] (U1) to[bend right=8] node[map,below] {$F_{j+1,2}$} (V1);
  \draw[arrow] (U0) to[bend left=8] node[map,above] {$F_{j,1}$} (V0);
  \draw[arrow] (U0) to[bend right=8] node[map,below] {$F_{j,2}$} (V0);
  \draw[arrow] (U1) -- node[map,left] {$P_j$} (U0);
  \draw[arrow] (V1) -- node[map,right] {$Q_j$} (V0);
\end{tikzpicture}
\caption{The representation maps $P_j=M_{c_{2j+2}}$ and $Q_j=M_{c_{2j+3}}$ intertwine both forward maps of the adjacent Kronecker pairs. The two resulting commutative squares identify $(P_j,Q_j)$ with a map of multiplicity spaces.}
\label{fig:cyclic-pairs}
\end{figure}

Since $G'$ is reductive, we can split $C_j\simeq E_j\oplus H_j^*$ equivariantly. Put $E=\bigoplus_jE_j$, $H=\bigoplus_jH_j$ and $h=\dim H$. The open set and the trace function now have the form
\begin{equation*}
 \mathcal U\simeq G_{\dv}\times^{G'}(E\times H\times H^*),\qquad
 f_{\dv}([g,e,z,\xi])=\xi(z)\,.
\end{equation*}
Here the associated bundle identifies $(g,b)$ with $(gk^{-1},kb)$ for $k\in G'$ and $b\in E\times H\times H^*$. The critical equations are $z=\xi=0$. Quotienting by $G_{\dv}$ therefore gives the critical stack $[E/G']$.

\smallskip
\noindent\emph{The induced stability.}
Each $e\in E$ determines a representation with one map $e_j:B_{j+1}\to B_j$ for each $j$. Its underlying parity-graded module is $R_n^{\oplus rm}$, hence semistable for $\lambda_{\mathrm{par}}$. For a $J$-submodule of $\lambda_{\mathrm{par}}$-weight zero, restriction to parity gives a subobject in the category of slope-zero semistable modules. Indeed, its submodules satisfy the ambient slope bound, and its quotient is semistable by taking preimages. The subobject decomposes along the disjoint pairs because it is fully graded. Each part has weight at most zero by semistability of its pair, so all have weight zero. As a subobject of the semisimple object $R_n\otimes B_j$ in this category, the $j$th part has the form $R_n\otimes U_j$ for a subspace $U_j\subseteq B_j$, by $\operatorname{End}(R_n)=\C$. Under the identification $E_j\simeq\Hom(B_{j+1},B_j)$ the return maps are $\operatorname{id}_{\mathcal P_{n-1}}\otimes e_j$ and $\operatorname{id}_{\mathcal P_n}\otimes e_j$. They preserve these subspaces exactly when $e_j(U_{j+1})\subseteq U_j$ for all $j$. Conversely every such collection gives a submodule of weight zero.

Write $\tau=\lambda_{\mathrm{par}}+t\nu$ with $\nu\in\primvec^\perp$ and $t>0$. The induced weight on the oriented cycle is
\begin{equation*}
 \zeta_j=n\nu(\basisvec{2j})+(n+1)\nu(\basisvec{2j+1}),\qquad
 \sum_j\zeta_j=0\,.
\end{equation*}
Every $\zeta$ of sum zero occurs, by varying the odd coordinates alone. List the vertices $j_1,\ldots,j_r$ in arrow order, so $j_{k+1}=j_k-1$ modulo $r$. Require $\zeta_{j_k}>0$ for $k<r$ and $\zeta_{j_r}<0$. These strict inequalities define a nonempty open cone in $\primvec^\perp$ for $\nu$. Choose a rational $\nu$ in it with $\nu(\uv)\ne0$ for all $\uv\in[0,\dv]_{\mathbb Z}\setminus\mathbb Q\primvec$ satisfying $\lambda_{\mathrm{par}}(\uv)=0$. This excludes only finitely many proper hyperplanes. For sufficiently small rational $t>0$, $\tau$ is admissible and preserves all strict signs of $\lambda_{\mathrm{par}}$ in the box. Only submodules of parity weight zero need testing, and their $\tau$-weight is $t\sum_j\zeta_j\dim U_j$.

Let $E^{\mathrm{ss}}\subset E$ denote the resulting semistable locus. A kernel line at any positive vertex would destabilize, so the first $r-1$ arrows are invertible. Conversely, these isomorphisms force the dimensions of subspaces of any cycle submodule to increase weakly up to $j_r$. Its weight satisfies
\begin{equation*}
 \sum_j\zeta_j\dim U_j
 =\sum_{k=1}^{r-1}\zeta_{j_k}\bigl(\dim U_{j_k}-\dim U_{j_r}\bigr)\le0\,.
\end{equation*}
The closing arrow is unrestricted. Thus $E^{\mathrm{ss}}\simeq(\mathrm{GL}_m)^{r-1}\times\mathbb A^{m^2}$.

\smallskip
\noindent\emph{The stack coefficient.}\label{par:alternating-stack}
On the slice $E\times H\times H^*$, the semistable open and the product $E^{\mathrm{ss}}\times H\times H^*$ intersect in an open containing their common critical locus $E^{\mathrm{ss}}\times\{0\}\times\{0\}$. By locality and support of vanishing cycles, either open gives the same contribution. The function $\xi(z)$ has weight one under dilation of the $H^*$ factor over $E^{\mathrm{ss}}\times H$. Its linear coefficient vanishes precisely on $E^{\mathrm{ss}}\times\{0\}$. Dimensional reduction~\cite[Corollaries~A.7 and~A.9]{Dav} therefore gives the class $\mathbb L^h[E^{\mathrm{ss}}]$ before normalization, where $\mathbb L=y^2$.

The torsor $G_{\dv}\to G_{\dv}/G'$ is Zariski locally trivial because $G'$ is a product of general linear groups. In each local trivialization the function is independent of the orbit coordinates. Smooth pullback of vanishing cycles and additivity thus supply the factor $[G_{\dv}]/[G']$ before division by $[G_{\dv}]$. Since $\dim E=\dim G'=rm^2$, we have
\begin{align*}
 \dim V_{\dv}&=\dim G_{\dv}-\dim G'+\dim E+2h=\dim G_{\dv}+2h\,,\\
 A_*(m\primvec;y)
 &=(-y)^{-2h}\mathbb L^h\frac{[E^{\mathrm{ss}}]}{[G']}
 =\frac{\mathbb L^{m^2}}{[\mathrm{GL}_m]}
 =\prod_{k=1}^m(1-\mathbb L^{-k})^{-1}\,.
\end{align*}
The last identity follows by choosing an ordered basis one vector at a time. For $n=0$ the spaces $L_j$ and $H$ vanish and this computation starts directly with the oriented cycle.

Although $\tau$ may depend on $m$, the coefficient is independent of the admissible perturbation. Set $F(T)=1+\sum_{m\ge1}A_*(m\primvec;y)T^m$. The product formula gives $(1-T)F(T)=F(\mathbb L^{-1}T)$. Taking the ordinary logarithm and comparing coefficients yields
\begin{equation*}
 \log F(T)=\sum_{k\ge1}\frac{T^k}{k(1-\mathbb L^{-k})}\,,\qquad
 F(T)=\Exp\!\left(\frac{T}{1-\mathbb L^{-1}}\right)
\end{equation*}
by~\eqref{eq:adams}. Since $(y^{-1}-y)/(1-\mathbb L^{-1})=-y$, equation~\eqref{eq:ray} gives the claimed invariants.
\end{proof}
\section{The standard \texorpdfstring{$Y^{p,q}$}{Y(p,q)} quivers}\label{sec:cells}
\subsection{Ordinary gaps and impurity gaps}
The vertex set is $\Z/(2p)\Z$. Write $A_j=2j$ and $B_j=2j+1$ for the vertices of the $j$th pair, where $j\in\Z/p\Z$. Every pair has two arrows $a_{A_j},b_{A_j}:A_j\to B_j$. The gap from pair $j$ to pair $j+1$ has type $\kappa_j\in\{0,1\}$, with $\sum_j\kappa_j=q$. For the arrows at this gap put $i=A_j$, so that its two pairs occupy the consecutive vertices $i,i+1,i+2,i+3$. Figure~\ref{fig:cells} uses the same subscripts as the potential below.

\begin{itemize}
\item An ordinary gap ($\kappa_j=1$) has two forward arrows $a_{i+1},b_{i+1}:i+1\to i+2$ and two return arrows $c_{i+2}:i+2\to i$ and $c_{i+3}:i+3\to i+1$.
\item An impurity gap ($\kappa_j=0$) has one forward arrow $z_{i+1}:i+1\to i+2$ and one return arrow $t_{i+3}:i+3\to i$.
\end{itemize}
Thus the subscript of every arrow is its tail, as in the McKay quiver.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
  \foreach \offset/\ordinary in {0/1,7.8/0}{
    \begin{scope}[xshift=\offset cm]
      \node[vertex] (a) at (0,0) {$i$};
      \node[vertex] (b) at (1.72,0) {$i+1$};
      \node[vertex] (c) at (3.44,0) {$i+2$};
      \node[vertex] (d) at (5.16,0) {$i+3$};
      \draw[arrow] (a) to[bend left=12] node[map,above] {$a_i$} (b);
      \draw[arrow] (a) to[bend right=12] node[map,below] {$b_i$} (b);
      \draw[arrow] (c) to[bend left=12] node[map,above] {$a_{i+2}$} (d);
      \draw[arrow] (c) to[bend right=12] node[map,below] {$b_{i+2}$} (d);
      \ifnum\ordinary=1
        \draw[arrow] (b) to[bend left=12] node[map,above] {$a_{i+1}$} (c);
        \draw[arrow] (b) to[bend right=12] node[map,below] {$b_{i+1}$} (c);
        \draw[arrow] (c.north) to[out=125,in=55,looseness=1.1]
          node[map,above] {$c_{i+2}$} (a.north);
        \draw[arrow] (d.south) to[out=-125,in=-55,looseness=1.1]
          node[map,below] {$c_{i+3}$} (b.south);
        \node[font=\small] at (2.58,-2) {Ordinary gap ($\kappa_j=1$)};
      \else
        \draw[arrow] (b) -- node[map,above] {$z_{i+1}$} (c);
        \draw[arrow] (d.north) to[out=140,in=40,looseness=1.04]
          node[map,above] {$t_{i+3}$} (a.north);
        \node[font=\small] at (2.58,-2) {Impurity gap ($\kappa_j=0$)};
      \fi
    \end{scope}}
\end{tikzpicture}
\caption{The arrows at gap $j$, with $i=A_j=2j$. The left pair is $(A_j,B_j)$ and the right pair is $(A_{j+1},B_{j+1})$. Consecutive diagrams share the two arrows between the vertices of their common pair.}
\label{fig:cells}
\end{figure}

With right-to-left composition the potential is $W=\sum_j W_j$. The contribution from gap $j$, with $i=2j$, is~\cite[(3.8)]{BF}
\begin{equation}\label{eq:gap}\begin{aligned}
 W_j&=c_{i+2}(b_{i+1}a_i-a_{i+1}b_i)
       +c_{i+3}(b_{i+2}a_{i+1}-a_{i+2}b_{i+1})
          &&(\kappa_j=1),\\
 W_j&=t_{i+3}(b_{i+2}z_{i+1}a_i-a_{i+2}z_{i+1}b_i)
          &&(\kappa_j=0).
\end{aligned}\end{equation}
If all $p$ gaps are ordinary, the two terms in the first line are precisely the summands of~\eqref{eq:cyclic-W} at $i$ and $i+1$. Summing over $j$ recovers the McKay quiver with potential at $N=2p$. We now assume $0<q<p$.

For $(p,q)=(3,2)$ take $\kappa=(1,1,0)$ and relabel vertex $i$ by $i+1$. Identify each forward doublet $(a_i,b_i)$ with the two components $(\Phi^1,\Phi^2)$ on the corresponding edge. The remaining identifications are
\[
 (c_2,c_3,c_4,c_5,z_5,t_1)
 =(\Phi_{31},\Phi_{42},\Phi_{53},\Phi_{64},\Phi_{61},\Phi_{25}).
\]
The ten terms of~\eqref{eq:gap} then give the potential of~\cite[(6.59)]{MP} up to cyclic rotation.

\subsection{Consistency of the tiling}
The face words give the torus tiling of~\cite[\S9.3.1]{FH}. To check this for every cyclic order, glue the directed face polygons with opposite orientations for the two signs. Each arrow occurs once with each sign. At each end of either doublet a gap contributes a path in the vertex link joining its two arrows. For example, writing subscripts relative to $i$, the four paths for an ordinary gap are
\[
 (a_0,c_2,b_0),\quad(a_0,b_1,c_3,a_1,b_0),\quad
 (a_2,b_1,c_2,a_1,b_2),\quad(a_2,c_3,b_2).
\]
For an impurity they have the same endpoints, with single intermediate arrows $t_3,z_1,z_1,t_3$, respectively. The adjacent paths join to give circles. The gluing is connected with $2p$ vertices, $4p+2q$ arrows and $2p+2q$ faces, hence is an oriented torus. Assign charge $r$ to the arrows by
\[
 r(a_i)=r(b_i)=
 \begin{cases}\tfrac12 & i\ \text{even},\\[1pt]\tfrac34&i\ \text{odd},\end{cases}
 \qquad
 r(z_i)=\tfrac14,\qquad r(c_i)=r(t_i)=\tfrac34
\]
wherever the indicated arrows occur. Each face has charge two. At $A_j$, the arrows $a_{A_j},b_{A_j}$ contribute one to the sum of $1-r$ over incident arrows. Gap $j-1$ contributes $3/4$ and gap $j$ contributes $1/4$, for either gap type. At $B_j$ the two gap contributions are exchanged. These positive charges give consistency by Bocklandt's criterion~\cite[Theorem~10.1]{Bock}.
\subsection{Proper supports and the four-pair calculation}\label{sec:remaining}
Let $S\subsetneq Q_0$ be a nonempty support and set $\dv=m\one_S$ with $m\ge1$. We call a vertex in $S$ \emph{occupied} and an arrow \emph{internal} if both endpoints belong to $S$. An arrow with an endpoint outside $S$ has zero map in every representation of dimension vector $\dv$. Every arrow is contained in one vertex pair or joins consecutive pairs. For this reason four consecutive pairs, with the three intervening gaps, suffice for the local calculation below.

\begin{lemma}\label{lem:local}
At $i\in S$, put $w_i=\theta_{\one_S}(\basisvec{i})$. Let $M$ have dimension vector $m\one_S$ and be semistable for an admissible weight $\tau$. If $w_i>0$ and $\alpha$ is the unique internal arrow leaving $i$, then $M_\alpha$ is an isomorphism. If $w_i<0$ and $\alpha$ is the unique internal arrow entering $i$, the same conclusion holds. If one path in a Jacobian relation has a zero map and all but one factor in the other path are isomorphisms, the remaining factor has zero map.
\end{lemma}
\begin{proof}
At an occupied vertex $w_i$ is the number of internal incoming arrows minus the number of internal outgoing arrows, and $\theta_{\dv}(\basisvec{i})=mw_i$. For $w_i>0$, a line in $\ker M_\alpha$ would give a submodule of positive $\tau$-weight. For $w_i<0$, a one-dimensional quotient of $\operatorname{coker}M_\alpha$ would give a quotient of negative $\tau$-weight. Admissibility preserves the indicated strict signs. Thus $M_\alpha$ is injective in the first case and surjective in the second. Its source and target both have dimension $m$. The last assertion follows by canceling the invertible maps on the left and right of the remaining factor.
\end{proof}

We use a weaker form of Lemma~\ref{lem:pivot} in which the perturbation is chosen \emph{after} finding a closed subset. First mark all internal arrows whose maps Lemma~\ref{lem:local} forces to be isomorphisms. Next apply the Jacobian relations once, simultaneously, to detect zero maps. For a nonempty proper subset $T\subset S$, the full spaces on $T$ form a submodule if no surviving arrow leaves $T$. They form a quotient if no surviving arrow enters $T$. In the first case it suffices that $w(T)=\sum_{i\in T}w_i\ge0$, and in the second that $w(T)\le0$. Indeed, a strict sign already contradicts $\tau$-semistability. If $w(T)=0$, choose $\tau$ sufficiently close to $\theta_{\dv}$ in $\dv^\perp$, with $\tau(\one_T)>0$ for the submodule or $\tau(\one_T)<0$ for the quotient. This is possible since $\one_T$ is not proportional to $\dv$. Avoiding finitely many other hyperplanes gives admissibility. The marked isomorphisms used only strict attractor signs, so they persist. In the notation of Lemma~\ref{lem:pivot}, a \emph{witness} is therefore a nonempty proper $T\subset S$ satisfying
\begin{equation}\label{eq:witness}
 \big(\operatorname{out}_E(T)=\varnothing,\ w(T)\ge0\big)
 \quad\text{or}\quad
 \big(\operatorname{in}_E(T)=\varnothing,\ w(T)\le0\big)
\end{equation}
after this single pass. Here only $E$ changes. The weights are always computed from $E_0$.

For example, suppose both vertex pairs flanking an impurity gap are occupied and the neighboring pairs outside them are empty. Set $i=2j$ at the leftmost occupied vertex. The maps $M_{z_{i+1}}$ and $M_{t_{i+3}}$ are isomorphisms. Taking the cyclic derivatives at $a_i,b_i,a_{i+2},b_{i+2}$ gives relations whose outside paths have zero map. Canceling the two isomorphisms makes all four maps at these arrows zero. The full spaces on $T=\{B_j,A_{j+1}\}$ form a submodule with $w(T)=0$.

\begin{proposition}\label{prop:windows}
In a cyclic arrangement of $p$ vertex pairs with $0<q<p$ ordinary gaps, every proper support $S$ of size at least three admits a witness of at most two vertices.
\end{proposition}
\begin{proof}
Unroll the cyclic word and retain four consecutive vertex pairs, numbered $0,1,2,3$, with the three intervening gaps. For pair $j$, write $o_j=0,1,2,3$ according as $S$ contains neither vertex, only $A_j$, only $B_j$, or both. Use the gap flags $\kappa_j$ from Section~\ref{sec:cells}. At pairs 1 and 2 the incoming and outgoing arrows are all present in the strip before imposing the support. Mark the arrows with forced isomorphisms at occupied vertices of these two pairs by Lemma~\ref{lem:local}. Use only cyclic derivatives for which both faces lie in the strip. Test all one- and two-element subsets of the occupied vertices of pairs 1 and 2, discarding a window when any such subset is a witness.

This test gives valid implications for every period $p\ge2$. Each central vertex in the unrolled quiver has its complete star, and each arrow incident to its projection lifts uniquely at that vertex. All relations used in the strip descend to Jacobian relations. The two central pairs project to distinct pairs, so a tested $T$ projects injectively and has the same sum of vertex weights downstairs. If every surviving arrow from $T$ has its target in $T$ upstairs, this holds after projection as well. The dual assertion holds for entering arrows. With $|S|\ge3$, its projected subset is proper. These observations also cover $p=2,3$, when the outer pairs can repeat central pairs.

To track overlaps give pair $j$ the letter $\ell_j=(o_j,\kappa_j)$, where $\kappa_j$ labels the gap from pair $j$ to pair $j+1$. There are eight letters. The states of a directed graph are triples of consecutive letters. Each retained window gives the transitions
\[
 (\ell_0,\ell_1,\ell_2)\ \longrightarrow\ (\ell_1,\ell_2,(o_3,k)),
 \qquad k\in\{0,1\}.
\]
The last gap is free since the test used only the three gaps $\kappa_0,\kappa_1,\kappa_2$. A cyclic word with no witness gives a closed walk, which lies in a strongly connected component containing a directed cycle.

The components containing directed cycles can be determined as follows.
\begin{enumerate}
\item For each of the $2^3$ gap lists build its four-pair quiver and its pairs of complementary paths. For each of the $4^4$ occupancy lists mark the arrows whose endpoints are occupied and compute $w_i$ at each occupied central vertex.
\item Mark the unique internal arrows prescribed by Lemma~\ref{lem:local}. For each ordered pair of complementary paths, if the first path uses an unoccupied endpoint and the second has exactly one unmarked factor, remove that factor from the surviving arrows. All deletions are simultaneous, using the original internal arrows and isomorphisms.
\item For each central subset $T$ of size one or two, test for a witness as above. Add both transitions for every retained window. For each state $v$, find all states reachable from $v$ by repeatedly adding neighbors. Its component consists of the reachable states from which $v$ is reachable. Keep components of size greater than one and singleton components with a self-loop.
\end{enumerate}
In lexicographic order of the gap triples, the numbers of retained windows are
\[
 (31,34,31,36,34,36,36,37).
\]
Thus 275 of the 2,048 windows survive, giving 550 transitions on 512 possible states. The components containing cycles are as follows. In the first two rows the states are all triples drawn from the indicated letters.
\begin{center}
\begin{tabular}{lcc}
\toprule
Letters in the component & States & Internal transitions\\ \midrule
$(0,0),(0,1)$ & 8 &16\\
$(3,0),(3,1)$ & 8 &16\\
$(1,1)$ &1&1\\
$(2,1)$ &1&1\\
\bottomrule
\end{tabular}
\end{center}
In the first row the support is empty and in the second it is full. Both remaining rows require every gap to be ordinary. Since the given cyclic word contains an impurity, none of these cases describes $S$. Thus some four-pair window gives a witness. At the all-ordinary endpoint, the last two rows of the table are exactly the supports of the two parity indicators of Theorem~\ref{thm:cyclic}.
\end{proof}

\begin{lemma}\label{lem:ysupport}
For a standard $Y^{p,q}$ quiver with $0<q<p$, let $S$ satisfy $2\le |S|<2p$. For each $m\ge1$ some admissible weight for $m\one_S$ has empty semistable locus.
\end{lemma}
\begin{proof}
For $|S|\ge3$ Proposition~\ref{prop:windows} gives, for each $m$, an admissible weight for which no representation of dimension vector $m\one_S$ is semistable. For $|S|=2$, the arrows between its vertices all run in one direction if there are any. Every arrow between opposite rows in distinct pairs goes from a $B$-vertex to an $A$-vertex. Within a pair both arrows go from $A_j$ to $B_j$. Same-row returns run backwards across ordinary gaps. Two such returns can face one another only at period two, when $q=1$ so only one gap is ordinary. Thus a two-vertex support with any arrow has a sink of strictly positive weight. If the two vertices have no arrow between them, choose an admissible weight positive on the standard basis vector of either vertex. In either case semistability is impossible.
\end{proof}
\section{Splitting a vertex in the \texorpdfstring{$X^{p,q}$}{X(p,q)} construction}\label{sec:split}
\subsection{The six local faces}
In a standard word with $0<q<p$, choose an ordinary gap followed by an impurity gap. Denote the three successive pairs by $(F,A)$, $(B,C)$ and $(D,E)$. Replace $B$ by $L,R$ as in Figure~\ref{fig:split}. The local names in the figure abbreviate arrows by their roles in this one replacement. The doublets at $F,D$ keep their names. In traversal order the nine other arrows have endpoints
\[
\begin{array}{c|ccccccccc}
 \text{arrow}&x&u&h&v&z&r&s&t&k\\ \hline
 \text{tail}&A&A&L&L&R&R&C&E&C\\
 \text{head}&L&R&R&C&C&F&A&L&D .
\end{array}
\]
Here $s$ denotes the arrow $C\to A$ only within the local construction. The two gap contributions are replaced by
\begin{equation}\label{eq:split}
 W_{\rm split}=kzhtb_D+svx+rua_F-a_Dkvt-szu-rhxb_F .
\end{equation}
The products in~\eqref{eq:split} use right-to-left composition. Setting $h=1$ and merging $L,R$ recovers the two old gaps, up to cyclic rotation under the identifications
\[
 (x,u,z,v,r,s,t,k)=(a_A,b_A,a_B,b_B,c_B,c_C,t_E,z_C).
\] This is the vertex split of~\cite[(3.3)--(3.5)]{HKW}. Outside this block there are $q-1$ ordinary gaps and $p-q-1$ impurity gaps in any order. If $p=2$, the pairs $(D,E)$ and $(F,A)$ coincide. The arrows $t,x$ then have the same endpoints but remain distinct.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
  \node[vertex] (F) at (0,0) {$F$};
\node[vertex] (A) at (2.1,0) {$A$};
\node[vertex] (L) at (5.1,1.15) {$L$};
\node[vertex] (R) at (5.1,-1.15) {$R$};
\node[vertex] (C) at (8.1,0) {$C$};
\node[vertex] (D) at (10.3,0) {$D$};
\node[vertex] (E) at (12.4,0) {$E$};
\foreach \i/\j in {F/A,D/E}{
 \draw[arrow] (\i) to[bend left=13] node[map,above] {$a_{\i}$} (\j);
 \draw[arrow] (\i) to[bend right=13] node[map,below] {$b_{\i}$} (\j);}
\draw[arrow] (A) -- node[map,above] {$x$} (L);
\draw[arrow] (A) -- node[map,below] {$u$} (R);
\draw[arrow] (L) -- node[map,above] {$v$} (C);
\draw[arrow] (R) -- node[map,below] {$z$} (C);
\draw[arrow] (C) -- node[map,above] {$k$} (D);
\draw[arrow] (C) -- node[pos=.30,map,above] {$s$} (A);
\draw[arrow,preaction={draw=white,line width=3pt}] (L) -- node[pos=.33,map,right] {$h$} (R);
\draw[arrow] (E) to[out=137,in=15] node[map,above=1pt] {$t$} (L);
\draw[arrow] (R) to[out=198,in=-55] node[map,below=1pt] {$r$} (F);
\end{tikzpicture}
\caption{The split replaces the pair $(B,C)$ by $(L,R,C)$. The arrow $h$ crosses $s$ without meeting it. Identifying $(D,E)$ with $(F,A)$ at $p=2$ identifies the two displayed doublets.}
\label{fig:split}
\end{figure}

To see that we still have a torus, glue polygons for the directed face words with opposite orientations for opposite signs. The link of a vertex has the incident arrows as nodes and a link edge for each corner of a polygon. Before the split the link of $B$ has cyclic order $x,v,t,z,u,r$. After the split the new links have orders $x,v,t,h$ and $h,z,u,r$. All other links are unchanged up to renaming. The gluing is connected and oriented. The split adds one vertex and one arrow while preserving the number of faces, so the Euler characteristic stays zero. This gives the torus with $2p+1$ vertices, $4p+2q+1$ arrows and $2p+2q$ faces.

Keep the charges of Section~\ref{sec:cells} outside the replacement and on the doublets at $F,D$. In the order $(x,u,h,v,z,r,s,t,k)$ give the nine arrows charges
\[
 \tfrac18(5,6,1,4,3,6,7,6,2).
\]
Each new face has total charge two. At each of $L,R,C$ there are four incidences of total charge two. The contributions of the nine arrows to the second sum in~\eqref{eq:R} at $F,A,D,E$ are $(2,6,6,2)/8$, respectively, as before the split. At coincident vertices add the corresponding contributions. This verifies consistency.

\subsection{A calculation with one triple}\label{sec:split-test}
\begin{proposition}\label{prop:split}
Every split phase with $0<q<p$ satisfies the proper-support hypothesis of Theorem~\ref{thm:transfer}.
\end{proposition}
\begin{proof}
We use the test of Section~\ref{sec:pivot} on overlapping strips. For $p\ge3$ there are $p$ cells, one triple $(L,R,C)$ and $p-1$ pairs. In a pair the two bits of a mask have values $1,2$ in the displayed vertex order, and in the triple the three bits have values $1,2,4$. Use cell types $\mathsf O,\mathsf I$ for pairs followed by an ordinary or impurity gap, $\mathsf L$ for $(F,A)$ and $\mathsf T$ for the triple. The allowed adjacencies are
\[
 \mathsf O,\mathsf I\ \longrightarrow\ \mathsf O,\mathsf I,\mathsf L,\qquad
 \mathsf L\ \longrightarrow\ \mathsf T,\qquad
 \mathsf T\ \longrightarrow\ \mathsf O,\mathsf I .
\]
A word in our family has precisely one $\mathsf T$. The adjacency rules alone allow more, which will be useful for enumerating short strips.

Build a strip on four cells with three intervening gaps. Include the internal arrows in each cell and the faces at each of its three gaps. Across $\mathsf L\mathsf T$ take the four terms of~\eqref{eq:split} containing $s$ or $r$. Across the next gap take the two remaining terms. Retain only the derivatives with both complementary paths present. The two middle cells have their entire stars. As in Proposition~\ref{prop:windows}, projecting a strip to the cyclic quiver preserves all these local implications even if the two outer cells coincide.

Suppose first that the support, of size at least two, is contained in two adjacent cells. Put these in the middle and take empty outer masks. Use the first occupied vertex in cell order as pivot. Step 1 of the test checks every nonempty proper subset of the occupied middle vertices and step 2 uses all these vertices. There are 722 such masked strips over the allowed types, counting different outer types separately. Each gives a contradiction.

Now suppose the support extends beyond every two adjacent cells. For each strip write $B'$ for the set of occupied middle vertices. Choose a pivot in $S\setminus B'$. For either $\lambda=1$ or $-1$, the signs on nonempty $U\subseteq B'$ are exactly the signs of
\[
 (|B'|+1)w(U)+\lambda |U| .
\]
Indeed the correction breaks ties without changing any nonzero sign. This formula uses only the strip. Check all such $U$, including $B'$ itself when nonempty, for a positive submodule or a negative quotient. Mark isomorphisms only at the vertices of $B'$ and cancel in the retained relations, repeating the steps of Section~\ref{sec:pivot}. Discard a strip if either choice of sign gives a contradiction. We need only one successful strip, so the choices of pivot and sign need not agree between strips.

As before, each retained strip gives an edge from the first three letters to the last three, where a letter consists of a type and a mask. Enumerate allowed type strings of length four, then all masks independently at their cells. This gives 21,504 strips, 2,048 three-letter states and 2,743 retained edges. Computing mutual reachability gives three components containing cycles. Two are singletons, the constant letters $(\mathsf O,1)$ and $(\mathsf O,2)$. The third has 67 states and 180 internal edges. The following are the projections of its states needed here.
\begin{center}
\begin{tabular}{ll}
\toprule
Positions inspected & Possible masks or letters\\ \midrule
Adjacent pairs of two-vertex cells & $(0,0),(3,3)$\\
Three cells centered at $\mathsf T$ & $(0,0,0),(0,5,3),(3,2,0),(3,5,3),(3,7,3)$\\
Predecessor of $(\mathsf L,3),(\mathsf T,5)$ & $(\mathsf I,3)$\\
\bottomrule
\end{tabular}
\end{center}
For example, the second row is obtained by keeping the states whose middle type is $\mathsf T$ and forgetting the three types. The first and third rows give necessary restrictions. The middle row lists precisely the mask triples that occur.

A closed walk with one triple must lie in the third component. The two-vertex cells form a single chain around the complement of the triple, so the first row forces them all to have the same mask. The second row then leaves the empty support, the full support, or the support missing just $R$. In this last case the preceding gap is an impurity by the last row.

Write $(U,V)$ for the pair immediately before $(F,A)$ and $z_V:V\to F$, $t_A:A\to U$ for the arrows of this impurity. Restricting the weight to $S$ gives
\[
 w|_S=\basisvec A^*+\basisvec L^*-\basisvec C^*-\basisvec F^* .
\] The sole entrance $z_V$ to $F$ and the sole exit $v$ from $L$ are isomorphisms. The derivative at $s$ gives $vx=zu=0$, so $x=0$. Thus $t_A$ is the sole remaining exit at $A$ and is invertible. The two derivatives
\[
 \partial_{a_F}W=ru-z_V b_U t_A,\qquad
 \partial_{b_F}W=-rhx+z_V a_U t_A
\]
give $z_V b_U t_A=z_V a_U t_A=0$, since the other paths run through $R$. Both $a_U$ and $b_U$ vanish. No surviving arrow enters $\{V,F\}$ from outside, and the quotient on these two vertices has strictly negative weight. This also works for $p=3$ when $(U,V)=(D,E)$.

Finally let $p=2$. Number $(F,A,L,R,C)$ by $(2,3,1,4,5)$ and set $t=\mathtt{31a}$, $x=\mathtt{31b}$. Use $j=\min S$ in this numbering and $\lambda=1$. Directly applying the pivot test to~\eqref{eq:split} gives 18 stops at step 1 and five at step 3 on the first pass, then two at step 1 on the second pass. This covers all $2^5-5-2=25$ supports. The tests apply to every $m\ge1$.
\end{proof}
\section{The \texorpdfstring{$X^{3,q}$ and $Z^{3,q}$}{X(3,q) and Z(3,q)} phases}\label{sec:examples}
\subsection{Signed cycles and consistency}
We first recover the two split quivers at $p=3$ in the original labels and add a hexagonal example. Here $q=1,2$. We specify these phases by listing their cycles in traversal order. The symbol $\mathtt{ij}$ denotes an arrow $i\to j$, and suffixes $\mathtt a,\mathtt b$ distinguish parallel arrows. Thus the word $\mathtt{71\ 13\ 37}$ denotes the product $\mathtt{37}\,\mathtt{13}\,\mathtt{71}$. In each row below add the cycles in the left column and subtract those in the right column. The vertices are $1,\ldots,7$ in the first two blocks and $1,\ldots,8$ in the last.

\begin{center}
\begin{tabular}{cll}
\toprule
Phase & Positive cycles & Negative cycles\\ \midrule
$X^{3,1}$ & \texttt{23b 36 67 71 12} & \texttt{36 61 12 23a}\\
 & \texttt{56 61 15} & \texttt{57 71 15}\\
 & \texttt{45a 57 74} & \texttt{45b 56 67 74}\\
 & \texttt{23a 34 45b 52} & \texttt{23b 34 45a 52}\\ \midrule
$X^{3,2}$ & \texttt{45b 51 12 23 34} & \texttt{51 13 34 45a}\\
 & \texttt{71 13 37} & \texttt{72 23 37}\\
 & \texttt{67a 72 26} & \texttt{67b 71 12 26}\\
 & \texttt{45a 56b 64} & \texttt{45b 56a 64}\\
 & \texttt{56a 67b 75} & \texttt{56b 67a 75}\\ \midrule
$Z^{3,1}$ & \texttt{12 27 76 61} & \texttt{43 31 12 25 54b}\\
 & \texttt{25 54a 43 32} & \texttt{27 73 32}\\
 & \texttt{86 65 54b 48} & \texttt{65 54a 48 87 76}\\
 & \texttt{87 73 31 18} & \texttt{86 61 18}\\
\bottomrule
\end{tabular}
\end{center}

In Figure~\ref{fig:split}, $(F,A,L,R,C,D,E)$ is $(4,5,6,7,1,2,3)$ in the first block and $(6,7,1,2,3,4,5)$ in the second. The first block is~\cite[(3.9)]{HKW}. In~\cite[(3.10)]{HKW}, read $Y_{27}$ in the negative quartic as $Y_{26}$ and $Y_{71}$ in the last doublet contraction as $Y_{75}$. The path $6\to7\to1\to2$ must return to $6$, and $5\to6\to7$ must return to $5$. These choices agree with the construction in~\cite[(3.3)--(3.5)]{HKW}. As a cross-check, the two blocks agree with~\cite[(5.5), (5.34)]{Seong} up to an overall sign, with vertex lists $(7,4,1,5,2,6,3)$ and $(2,3,7,6,1,5,4)$, respectively, taking the opposite quiver and interchanging both components of each doublet in the second case. In the third block vertices $1,\ldots,8$ correspond in order to $1,1',2,2',3,3',4,4'$ in~\cite[Fig.~6]{OY}. In the notation of Section~\ref{sec:hex}, this is the word $\mathsf H\mathsf D\mathsf D\mathsf U$. The labels of halves $(0,1)$ in the four cells are $(2,1),(3,4),(5,6),(7,8)$, respectively. With $a_2=\mathtt{54b}$ and $b_2=\mathtt{54a}$, the two potentials agree up to a global sign. Multiplying the trace by $-1$ just rotates the base of the vanishing-cycle construction and leaves its weight realization unchanged.

In each block every arrow occurs once with each sign. Glue the face polygons along matching arrows, giving the two signs opposite orientations. At each vertex the link has the incident arrows as nodes and consecutive pairs in the face words as edges. Each link is a connected cycle. The graph is connected and the numbers of vertices, arrows and faces are respectively $(7,15,8)$, $(7,17,10)$ and $(8,16,8)$. Thus the resulting closed oriented surface has Euler characteristic zero and is a torus.

To check~\eqref{eq:R}, sort arrow names lexicographically. The digits in the last column are successive numerators of the charges with common denominator $D$.
\begin{center}
\begin{tabular}{ccc}
\toprule
Phase & $D$ & Numerators\\ \midrule
$X^{3,1}$ & 4 & \texttt{133212322332122}\\
$X^{3,2}$ & 5 & \texttt{13231433344333343}\\
$Z^{3,1}$ & 3 & \texttt{1212121122212121}\\
\bottomrule
\end{tabular}
\end{center}
All numerators are positive. Their sum on each face is $2D$ and the sum of their complements in $D$ at each vertex is $2D$. For example, $\mathtt{45b\ 51\ 12\ 23\ 34}$ has numerator sum $3+3+1+2+1=10$.

\subsection{Three calculations in the original labels}
Apply the test of Section~\ref{sec:pivot} with $j=\min S$ and $\lambda=1$.
For example, take $S=\{1,3,7\}$ in $X^{3,2}$. The three internal arrows form a directed triangle, so $w_i=0$ on $S$. The signs come from $(\beta_1,\beta_3,\beta_7)=(-2,1,1)$. The maps on $\mathtt{37}$ and $\mathtt{71}$ are invertible. The derivative at $\mathtt{13}$ equates their composite with the path $\mathtt{34\ 45a\ 51}$ through unoccupied vertices, a contradiction.

\begin{proposition}\label{prop:finite}
The three phases satisfy the proper-support hypothesis of Theorem~\ref{thm:transfer}.
\end{proposition}
\begin{proof}
For each block form the set of arrow names and the two complementary paths for each name by cyclic rotation followed by deletion. Enumerate all subsets of the vertex set of sizes $2,\ldots,n_Q-1$ and apply the three steps above, testing every proper nonempty subset in step 1. Let $C_k$ and $D_k$ count stops in steps 1 and 3, respectively, after $k$ rounds of discards beyond initialization. The resulting counts are
\begin{center}
\begin{tabular}{crrrrrr}
\toprule
Phase & $C_0$ & $C_1$ & $C_2$ & $D_0$ & $D_1$ & Total\\ \midrule
$X^{3,1}$ & 103&5&1&10&0&119\\
$X^{3,2}$ & 91&14&1&13&0&119\\
$Z^{3,1}$ & 216&4&0&23&3&246\\
\bottomrule
\end{tabular}
\end{center}
In each row the total equals $2^{n_Q}-n_Q-2$. Every support under consideration therefore gives a contradiction, uniformly in $m$.
\end{proof}

\subsection{Perfect matchings and the diagonal}
For a perfect matching $P$ and a cycle $c$ let $\deg_P(c)$ count the arrows of $P$ on $c$, with multiplicity. The toric diagram is the matching polygon~\cite[\S2.2]{Des}. We compute it in coordinates $(\deg_P(c),\deg_P(d))$ for the following cycles. The last column lists the corners counterclockwise, writing $uv$ for $(u,v)$.
\begin{center}
\begin{tabular}{clll}
\toprule
Phase & $c$ & $d$ & Corners\\ \midrule
$X^{3,1}$ & \texttt{45b 57 74} & \texttt{15 52 23a 36 61} & $01,10,21,13,02$\\
$X^{3,2}$ & \texttt{26 67b 72} & \texttt{13 37 75 51} & $00,10,21,13,01$\\
$Z^{3,1}$ & \texttt{12 27 73 31} & \texttt{12 25 54a 48 86 61} & $00,10,22,23,13,01$\\
\bottomrule
\end{tabular}
\end{center}
Choose one arrow from each positive cycle and retain the choices meeting each negative cycle exactly once. This enumerates $20,21,24$ perfect matchings, respectively. In each row the distinct degree pairs consist of the displayed corners and $(1,1),(1,2)$. All three rows contain $(0,1)$. Differences of matching indicators are integral cocycles, since their sum along every face is zero. Subtracting the matching at $(1,1)$ from those at $(0,1)$ and $(1,2)$ gives a pairing matrix $\operatorname{diag}(-1,1)$ on $c,d$. Unimodularity and the rank-two homology of the torus show that these are integral lattice coordinates up to translation. The polygons have primitive sides and normalized areas $7,7,8$. Pick's formula gives two interior lattice points in each case.

\subsection{The 34 phase calculations}\label{sec:atlas}
For $\mathcal A_X$ and $\mathcal A_Z$ we use the potentials and vertex labels of~\cite[\S\S5.1--5.2, 6.1--6.2]{Seong}, writing $\mathtt a,\mathtt b$ for components 1 and 2. Within each row the equation numbers in that reference advance by five from one phase to the next. The last column gives the corners of the matching polygon in the notation of the preceding subsection.
\begin{center}
\begin{tabular}{lcll}
\toprule
Model & $\ell$ & Equation & Corners\\ \midrule
25, $X^{3,1}$ & $1$--$5$ & $(5.5)$ to $(5.25)$ & $01,10,21,13,02$\\
26, $X^{3,2}$ & $1$--$3$ & $(5.34)$ to $(5.44)$ & $00,10,21,13,01$\\
41, $Z^{3,1}$ & $1$--$13$ & $(6.5)$ to $(6.65)$ & $00,10,22,23,13,01$\\
42, $Z^{3,2}$ & $1$--$13$ & $(6.74)$ to $(6.134)$ & $01,10,20,21,13,02$\\
\bottomrule
\end{tabular}
\end{center}
For each phase the signed cycles give a connected quiver without loops. Each arrow occurs once with each sign, the vertex links are circles and $|Q_0|-|Q_1|+\#\{\text{faces}\}=0$. To check consistency, set $n_\alpha=3r_\alpha$. The two conditions in~\eqref{eq:R} become
\[
 \sum_{\alpha\in f} n_\alpha=6,\qquad
 \sum_{\alpha\ \mathrm{incident\ to}\ i}(3-n_\alpha)=6 .
\]
Each of the 34 systems has a solution with $n_\alpha\in\{1,2,3\}$. One can verify this by taking, on each positive face $f$, the ordered compositions of six into $|f|$ parts of size at most three. The positive faces partition the arrows. Retain the choices satisfying the first equality on the negative faces and the second at every vertex.

For the polygon, let $C$ denote the set of corners in the relevant row. Enumerating perfect matchings as above and directed simple cycles of length at most six gives in each phase a pair $c,d$ with
\[
 \{(\deg_P(c),\deg_P(d)):P\in\mathcal P_{\rm all}\}
   = C\cup\{(1,1),(1,2)\}.
\]
To check the equality it suffices to form the vector $(\deg_P(c))_P$ for each such cycle and take ordered pairs of these vectors, keeping the same order of matchings in both. The three points $(0,1),(1,1),(1,2)$ again give a unimodular pairing. The four polygons have respectively $5,5,6,6$ boundary points and two interior points.

\begin{proposition}\label{prop:atlas}
All quivers in $\mathcal A_X\cup\mathcal A_Z$ satisfy the proper-support hypothesis of Theorem~\ref{thm:transfer}.
\end{proposition}
\begin{proof}
With $S$ fixed, try the pivots of Section~\ref{sec:pivot} in increasing order at $\lambda=1$. This excludes 7,332 of the 7,348 pairs of a phase and a support. We explain the two extra tests for the remaining 16. Both restart with every internal arrow. In a path, replace any consecutive subword by its counterpart in a Jacobian relation, in either direction. A path through a missing vertex acts by zero. Form an undirected graph on internal paths of lengths one through five and a symbol $\bot$. Join two paths if one substitution takes one to the other. Join a path to $\bot$ if a substitution visits a missing vertex, with no bound on the resulting length. Let $\sim$ denote connectivity. Thus $p\sim\bot$ implies $M(p)=0$ on every module with this support. We draw no conclusion from $p\not\sim\bot$.

\paragraph{Submodules generated at a vertex.}
Choose $i\in S$ with $w_i\ge0$. Beginning with the stationary path $\varepsilon_i$, define
\begin{equation}\label{eq:path-test}
 \mathcal T_0=\{\varepsilon_i\},\qquad
 \mathcal T_{k+1}=\{\alpha p:p\in\mathcal T_k,\ \alpha\in E_0,\
          s(\alpha)=t(p),\ \alpha p\not\sim\bot\}.
\end{equation}
Require $\mathcal T_n=\varnothing$ for some $n\le5$. All longer paths from $i$ then vanish because they have a zero prefix. Put $R'=\bigcup_{k<n}\{t(p):p\in\mathcal T_k\}$. The submodule $U$ generated by $M_i$ is zero off $R'$ and has dimension $m$ at $i$. Hence
\[
 w(\dimvec U)\ \ge\ m\left(w_i+\sum_{j\in R'}\min(0,w_j)\right).
\]
If the bracket is nonnegative and $R'\subsetneq S$, choose the pivot outside $R'$. Then $\xi(\dimvec U)=|\dimvec U|>0$, so even equality at zero gives a destabilizing submodule by the perturbation in Section~\ref{sec:pivot}.

The bracket is positive in eleven of the twelve cases below. It vanishes only for $S=\{1,2,3,4,5,7\}$ in phase 13 of $Z^{3,1}$, where the pivot correction gives strict positivity. In the next two tables a string of digits in a set column lists its vertices.
\begin{center}
\begin{tabular}{lccccc}
\toprule
Model & Phase & $S$ & $i$ & $R'$ & $n$\\ \midrule
$X^{3,1}$ & 4 & $234567$ & 5 & $23567$ & 5\\
          & 5 & $123567$ & 1 & $1356$ & 4\\
$Z^{3,1}$ & 10--12 & $1234567$ & 3 & $23467$ & 4\\
          & 13 & $123457$ or $1234578$ & 1 & $1245$ & 3\\
          & 13 & $1234567$ & 3 & $2347$ & 3\\
$Z^{3,2}$ & 10 & $1234578$ & 3 & $134578$ & 4\\
          & 12 & $1234578$ & 3 & $13458$ & 4\\
          & 13 & $234578$ & 3 & $3458$ & 3\\
          & 13 & $2345678$ & 6 & $234678$ & 4\\
\bottomrule
\end{tabular}
\end{center}

For example, in phase 4 of $X^{3,1}$ take $S=\{2,3,4,5,6,7\}$. The positive vertices are $5,6$, each of weight one, and the only negative vertex is 4, of weight $-2$. From 5 the search gives $R'=\{2,3,5,6,7\}$ and stops at length five. In particular $\mathtt{52a\ 24}$ and $\mathtt{52b\ 24}$ vanish by the derivatives at $\mathtt{45a}$ and $\mathtt{45b}$, whose other paths pass through vertex 1. The bracket is one.

\paragraph{Kernels of two paths.}
The last four cases have weights $+1$ at $p',q'$ and $-1$ at $u',v'$, with all others zero, in the orientation specified below. We may reverse the quiver and the relations and negate $w$. Indeed admissible semistability implies $w$-semistability on the support, and vector space duality takes the latter to $(-w)$-semistability on the opposite quiver by the quotient inequality.

For a common intermediate vertex $b$ write $p'bu'$ for the path $p'\to b\to u'$, and likewise for other endpoints. The two cross paths $p'bv'$ and $q'bu'$ vanish. Every path from $p'$ first reaching $\{u',v'\}$ is zero or equal to a path beginning with $p'bu'$. The corresponding prefix from $q'$ is $q'bv'$. To verify this, extend paths from each source, dropping a branch if its component contains $\bot$ or a word beginning with the required prefix. Reject the test if an unverified path has reached a negative vertex. In the four cases below all branches have terminated by three arrows, including paths with no further extension.
\begin{center}
\begin{tabular}{lcccc}
\toprule
Phase & $S$ & Orientation & $p'bu'$ & $q'bv'$\\ \midrule
$Z^{3,1}$, 13 & $1235678$ & opposite & $523$ & $721$\\
$Z^{3,1}$, 13 & $1345678$ & opposite & $543$ & $741$\\
$Z^{3,2}$, 13 & $1234567$ & given & $342$ & $745$\\
$Z^{3,2}$, 13 & $1235678$ & given & $382$ & $785$\\
\bottomrule
\end{tabular}
\end{center}
A nonzero kernel of $p'bu'$ would generate a nonzero submodule meeting neither negative vertex. Its weight is strictly positive. Thus $p'bu'$ is injective, and so is $q'bv'$. All four constituent maps are isomorphisms since the dimensions are equal. This contradicts the vanishing of the cross paths.

We summarize the exclusions by model. The first two numerical columns count the supports excluded at the least pivot and at a later pivot, respectively. The next two count the two path tests in the order above.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Model & Minimum & Later & Generated & Kernels & Total\\ \midrule
$X^{3,1}$ &593&0&2&0&595\\
$X^{3,2}$ &356&1&0&0&357\\
$Z^{3,1}$ &3182&8&6&2&3198\\
$Z^{3,2}$ &3185&7&4&2&3198\\ \midrule
All &7316&16&12&4&7348\\
\bottomrule
\end{tabular}
\end{center}
The total is $8(2^7-7-2)+26(2^8-8-2)$. The path arguments use the common dimension $m$ only through dimension inequalities and the invertibility of injective square maps. This proves the assertion for all multiplicities.
\end{proof}
\section{The horizontal cuts for \texorpdfstring{$Z^{p,q}$}{Z(p,q)}}\label{sec:hex}
\subsection{Hexagons and signed cycles}\label{sec:hex-faces}
Oota and Yasui construct $Z^{p,q}$ by adding a horizontal edge in one of the $2q-1$ uncut hexagons of their $X^{p,q}$ tiling~\cite[\S2, Fig.~4]{OY}. We give one presentation for all the cut positions. It is convenient to index the original hexagons, since a cut can change both the number of quiver vertices in a cell and the lengths of the face words.

Put $K=p+q$, $r=p-q$ and index the cells by $\Z/K\Z$ starting at zero. Their cyclic order is
\begin{equation}\label{eq:OYW}
 \mathsf O^\alpha\,\mathsf H\,\mathsf O^\beta\,\mathsf D^r\,\mathsf U,
 \qquad \alpha,\beta\ge0,\qquad \alpha+\beta=2q-2 .
\end{equation}
The horizontal cut is number $\alpha+1$ in the one-based numbering of~\cite{OY}. A cell of type $\mathsf O$ gives one vertex $(i,0)$. Each other cell gives two vertices $(i,0),(i,1)$ and an arrow $g_i:(i,1)\to(i,0)$. Number the sides clockwise from the top, starting at zero. Let $v_i(k)$ denote the vertex adjacent to side $k$ of cell $i$. It is $(i,1)$ on the indicated sides and $(i,0)$ elsewhere.
\[
\begin{array}{c|cccc}
 \text{type}&\mathsf O&\mathsf D&\mathsf U&\mathsf H\\ \hline
 \{k:v_i(k)=(i,1)\}&\varnothing&\{3,4,5\}&\{1,2,3\}&\{5,0,1\}.
\end{array}
\]
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,lab/.style={font=\small,inner sep=1pt}]
\foreach \shift/\type/\caseindex in {0/O/0,3.75/D/1,7.15/U/2,10.55/H/3}{
 \begin{scope}[xshift=\shift cm]
  \foreach \v/\t in {0/120,1/60,2/0,3/-60,4/-120,5/180}{
   \coordinate (p\v) at (\t:1.25);
  }
  \draw[draw=arrowblue,line width=.65pt] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--cycle;
  \ifnum\caseindex=0
   \foreach \a/\b/\n/\t in {0/1/0/90,1/2/1/30,2/3/2/-30,3/4/3/-90,4/5/4/-150,5/0/5/150}{
    \path (p\a) -- node[pos=.5,lab,shift={(\t:.24)}] {$\n$} (p\b);
   }
  \fi
  \ifnum\caseindex=1
   \draw[draw=cutred,line width=1.05pt] (p0)--(p3);
   \node[lab] at (.43,.25) {$0$}; \node[lab] at (-.43,-.25) {$1$};
  \fi
  \ifnum\caseindex=2
   \draw[draw=cutred,line width=1.05pt] (p4)--(p1);
   \node[lab] at (-.43,.25) {$0$}; \node[lab] at (.43,-.25) {$1$};
  \fi
  \ifnum\caseindex=3
   \draw[draw=cutred,line width=1.05pt] (p5)--(p2);
   \node[lab] at (0,-.49) {$0$}; \node[lab] at (0,.49) {$1$};
  \fi
  \foreach \i in {0,2,4}{\fill (p\i) circle (1.5pt);}
  \foreach \i in {1,3,5}{\draw[fill=white] (p\i) circle (1.5pt);}
  \node[lab] at (0,-1.75) {$\mathsf{\type}$};
 \end{scope}}
\end{tikzpicture}
\caption{Dimer cells for the horizontal cuts. The first hexagon numbers the sides. In the other cells the numbers label the two quiver vertices. Each thick edge is dual to an arrow from half 1 to half 0.}
\label{fig:hex}
\end{figure}

Here the subscript records the cell of the tail. The three other arrows with tail in cell $i$ are
\[
 a_i:v_i(0)\to v_{i-1}(3),\quad
 b_i:v_i(2)\to v_{i-1}(5),\quad
 c_i:v_i(4)\to v_{i+2}(1).
\]
Write $D_i,U_i,H_i$ for the one-letter word $g_i$ when the type is respectively $\mathsf D,\mathsf U,\mathsf H$, and for the empty word otherwise. In the traversal notation of~\eqref{eq:paths} the potential is
\begin{equation}\label{eq:OYfaces}
 W=\sum_i\left(
 [a_i D_{i-1} b_{i-1} H_{i-2} c_{i-2} U_i]
 -
 [b_i D_{i-1} a_{i-1} U_{i-2} c_{i-2} H_i]\right).
\end{equation}
Indeed the successive corners of cell $i$ from the upper left are black $i+1$, white $i$, black $i$, white $i+1$, black $i+2$, white $i+2$. The three cuts in Figure~\ref{fig:hex} join opposite corners. In particular the horizontal cut joins black $i$ to white $i+2$, as prescribed in~\cite[\S2]{OY}. Reading the cycles at white and black nodes gives~\eqref{eq:OYfaces}. For instance at $(p,q)=(3,2)$, taking $\alpha=0,1,2$ gives respectively $(5,4,1,0)$, $(6,2,2,0)$ and $(6,3,0,1)$ terms of lengths three through six, as in~\cite[\S2.2]{OY}.

Before the cuts each link is a hexagon and the two signs glue to an oriented surface. The $a$ arrows connect all cells. Splitting a cell divides its six sides into consecutive triples. Each triple together with the cut gives a four-cycle in the corresponding link. Connectivity is preserved, and each cut increases the vertex and arrow counts by one. We obtain $2p+2$ vertices, $4p+2q+2$ arrows and $2p+2q$ faces. Thus the surface is a torus. Since $K\ge3$, there are no loops.

\subsection{Positive charges}\label{sec:hex-R}
Let $\rho:Q_1\to\mathbb R$ be an arrow assignment. In~\eqref{eq:virtual} and the calculation below, lowercase arrow symbols stand for their values under $\rho$, and $D_i,U_i,H_i$ have value $\rho(g_i)$ when the corresponding cut occurs and zero otherwise. This convention applies first to charges and later to matching indicators. Define
\begin{equation}\label{eq:virtual}
 A_i=a_i+U_i+U_{i-1},\qquad B_i=b_i+H_i+H_{i-1},\qquad
 C_i=c_i+D_{i+1}-U_{i+1}-H_{i+1}.
\end{equation}
The sums along the two faces at index $i$ are $A_i+B_{i-1}+C_{i-2}$ and $B_i+A_{i-1}+C_{i-2}$. Give every cut charge $\epsilon=1/6$. Choose $x_i$ with
\[
 x_i+x_{i+1}=-D_i,\qquad
 x_i=x_{i+1}=-\epsilon/2\quad\text{if cell $i$ has type $\mathsf D$}.
\]
More explicitly, use $-\epsilon/2$ on both ends of every step in the $\mathsf D$ run and alternate signs on the remaining $2q$ steps. Set
\[
 A_i=B_i=\tfrac23+x_i,\qquad C_i=\tfrac23+D_{i+1}.
\]
This specifies the three side charges by~\eqref{eq:virtual}. They lie between $5/12$ and $10/12$, and each face sum is two. The six original side charges in clockwise order are
\[
 a_i,\ c_{i-2},\ b_i,\ a_{i+1},\ c_i,\ b_{i+1}.
\]
Their sum is $4-2(D_i+U_i+H_i)$. At $\mathsf D$ the first three sum to $2+2x_i=2-\epsilon$. At $\mathsf U$ the three on half zero sum to $2+x_i+x_{i+1}-U_i+U_{i+1}-U_{i-1}=2-\epsilon$. At $\mathsf H$ those on half one sum to $2+x_i+x_{i+1}-H_i+H_{i-1}-H_{i+1}=2-\epsilon$. Here there is just one cut of each of the latter two types. Including the cut gives total charge two on each four-valent vertex. This proves~\eqref{eq:R}.

\subsection{Reduction to two arcs}\label{sec:hex-strips}
Fix $S\subsetneq Q_0$ with $|S|\ge2$. Record its occupancy by a mask, assigning bit values 1 and 2 to halves zero and one. An uncut cell has just bit 1. To display the two $\mathsf O$ runs separately, read~\eqref{eq:OYW} starting at $\mathsf U$. The two \emph{arc supports} are given by the following constant masks on the indicated runs. Empty runs are ignored.
\begin{equation}\label{eq:arcs}
\begin{array}{c|ccccc}
 &\mathsf U&\mathsf O^\alpha&\mathsf H&\mathsf O^\beta&\mathsf D^r\\ \hline
 S_1&1&1&2&0&0\\
 S_2&2&0&1&1&3
\end{array}
\end{equation}

\begin{lemma}\label{lem:hex-windows}
Unless $S=S_1$ or $S=S_2$, for every $m\ge1$ some admissible weight for $m\one_S$ has empty semistable locus.
\end{lemma}
\begin{proof}
We treat periods $K<8$ directly and reduce the longer periods to overlapping strips. The arrows $c_i$ can skip one cell, so a strip must contain two cells on each side of its middle.

For $K<8$ build the cyclic quiver directly for every word of length $K$ in~\eqref{eq:OYW}. For each support apply Section~\ref{sec:pivot} with $\lambda=1$, trying the pivots in cell order and half zero first within a cell. The two middle count columns distinguish success at the first and a later pivot. Each remaining support agrees with a row of~\eqref{eq:arcs}.
\begin{center}
\begin{tabular}{crrrr}
\toprule
$K$ & Words & First & Later & Remaining\\ \midrule
3&1&56&0&0\\
4&1&246&0&0\\
5&4&1749&1&0\\
6&4&7116&1&1\\
7&9&33669&2&3\\
\bottomrule
\end{tabular}
\end{center}

Suppose $K\ge8$. Use successively strips of widths $l=6,7,8$. The allowed type strings at width $l$ are consecutive pieces of cyclic words~\eqref{eq:OYW} of length at least $l$. Enumerate them by taking $0\le\alpha,\beta\le l+1$ of even sum and $1\le r\le l$. Indeed one may shorten any longer $\mathsf O$ run to $l$ or $l+1$ of the same parity and any longer $\mathsf D$ run to $l$. A piece of length $l$ cannot see both boundaries across a longer run. Even if the piece begins and ends in the same run, the two observed parts together use at most $l$ cells.

A letter consists of a type and a mask. A candidate strip retains the arrows between its cells without wrapping and the faces of~\eqref{eq:OYfaces} whose three cells are inside. Only derivatives with both faces present are used. Put $B$ equal to the occupied vertices in the middle $l-4$ cells. All their incident arrows are present before imposing the support. As $l\le K$, the strip projects injectively on vertices. We make two separate tests.
\begin{enumerate}
\item If both two-cell flanks are empty and $|B|\ge2$, test the hypothesis $S=B$ by the first pivot on $B$ and $\lambda=1$. Every such test succeeds. Thus a support still under consideration must contain an occupied vertex outside the middle.
\item Choose a pivot outside $B$ and test each $\lambda=\pm1$ separately. As in Section~\ref{sec:split-test}, use the signs of $(|B|+1)w(T)+\lambda |T|$ on all nonempty $T\subseteq B$. Check for a positive subset with no exit or a negative subset with no entrance. Mark isomorphisms only at vertices of $B$, cancel in the retained relations, and repeat until a contradiction or no further deletion. Discard the strip if either sign gives a contradiction.
\end{enumerate}
The first test alone never discards a strip. The support might extend beyond two empty flanks. All implications in the second test concern the actual cyclic quiver, because the middle vertices have complete stars and every relation used is a relation downstairs.

At width six start with every allowed string and all its masks. After testing, form the graph with an edge from the first $l-1$ letters to the last $l-1$ letters of each surviving strip. Keep only edges lying on directed cycles, by mutual reachability of their endpoints. At the next width use precisely the strings spelled by two consecutive retained edges, filtering again for allowed types. This retains every candidate cyclic support, since its overlapping strips induce a closed walk at each width. The counts are
\begin{center}
\begin{tabular}{crrrrr}
\toprule
$l$ & Candidates & Test 1 & Edges after test 2 & Cyclic states & Cyclic edges\\ \midrule
6&105024&618&24441&1214&2561\\
7&4986&4&4379&931&1593\\
8&2476&0&2435&1352&2086\\
\bottomrule
\end{tabular}
\end{center}

It remains to impose the exact order of the runs in~\eqref{eq:OYW}. In the last graph take each state starting at $\mathsf U$ as a root. Its first mask prescribes a candidate pattern, empty for 0, full for 3 and $S_i$ for $i=1,2$. At each step read the first letter $(c,m)$ of the next state $v'$. From the root $v_0$ start with the tuple $(v_0,0,0,0)$. Its entries are the state, the stage $s$, the parity $e$ of the number of $\mathsf O$ cells read and the indicator $b$ of a discrepancy with the predicted mask. Write $m_*(s,c)$ for that prediction, using the stage to distinguish the two $\mathsf O$ runs. The only transitions before a return are
\[
\begin{array}{c|ccccc}
 (s,c)&(0,\mathsf O)&(0,\mathsf H)&(1,\mathsf O)&(1,\mathsf D)&(2,\mathsf D)\\ \hline
 s'&0&1&1&2&2
\end{array}
\]
with update
\[
 (v,s,e,b)\longmapsto
 \big(v',s',\,e+[c=\mathsf O]\bmod 2,\,b\lor[m\ne m_*(s,c)]\big).
\]
A letter $\mathsf U$ terminates the search along that branch. Accept the return only if $v'=v_0$, $s=2$ and $e=0$. These conditions enforce one $\mathsf H$, a nonempty $\mathsf D$ run and even $\alpha+\beta$. Conversely, every cyclic word of~\eqref{eq:OYW} surviving the strip tests admits such a return by starting at its unique $\mathsf U$.

For each root explore every reachable tuple once. There are 119 roots and 56,584 tuples summed over the searches, with no accepted return recording a difference. Recording the parity and stage allows arbitrarily long runs. Hence any surviving support is empty, full or one of~\eqref{eq:arcs}. This proves the lemma.
\end{proof}

\subsection{A path obstruction at the endpoints}\label{sec:hex-path}
\begin{proposition}\label{prop:OY}
Every horizontal cut of~\eqref{eq:OYW} satisfies the proper-support hypothesis of Theorem~\ref{thm:transfer}.
\end{proposition}
\begin{proof}
It remains to exclude the two arcs. In $S_1$ follow the cells in increasing order from $\mathsf U$ through $\mathsf O^\alpha$ to $\mathsf H$. In $S_2$ follow them from $\mathsf H$ through $\mathsf O^\beta\mathsf D^r$ to $\mathsf U$. Renumber the occupied cells $0,\ldots,L$ in this order. Only half zero is occupied at 0 and only half one at $L$. Within each internal $\mathsf D$ cell put half zero below half one. This orders all occupied vertices from bottom to top.

The internal $a,b$ arrows descend by one cell, and the cuts descend within $\mathsf D$ cells. These arrows always go down one position in the vertex order, since $a,b$ enter a $\mathsf D$ cell at half one and leave it at half zero. The internal $c$ arrows go up two cells, one for each interval $[i,i+2]\subseteq[0,L]$. There are no further arrows across the ends. Indeed a $c$ leaving cell $L$ would require half zero there, and a $c$ entering cell 0 would require half one. If the two ends are adjacent around the complementary side, the $a,b$ arrows across that side have a missing endpoint by the side table.

If $L=1$, which occurs only in $S_1$, there is no internal arrow. Either vertex is then a direct summand, and their nonzero perturbed weights have opposite signs. Assume $L\ge2$. Each step down from cell $i$ to $i-1$ has $1+[1<i<L]$ arrows. Each two-step interval accounts for one unit of descending flow at both of its steps and one ascending $c$. Thus the counts balance on each cell. In an internal $\mathsf D$ cell $i$, half one receives $1+[i+2\le L]$ descending arrows and sends the cut and $[i+2\le L]$ ascending arrows. Half zero sends $1+[i\ge2]$ descending arrows and receives the cut and $[i\ge2]$ ascending arrows. Consequently $w_j=0$ for each vertex $j\in S$.

Let $v_+$ and $v_-$ be the top and bottom vertices. We claim that for every representation supported on this arc,
\begin{equation}\label{eq:path-vanishing}
 M(p)=0\qquad\text{for every directed path }p:v_+\longrightarrow v_- .
\end{equation}
The direction matters. When $L=2$, for instance, $c_0$ runs from bottom to top. It suffices to check paths without a repeated vertex. Indeed a segment between two occurrences of a vertex $j$ lies in $\varepsilon_j J\varepsilon_j=Z(J)\varepsilon_j$ by consistency. If $p=p_2\ell p_1$ with $\ell=z\varepsilon_j$ for $z\in Z(J)$, then $M(p)=M(z)M(p_2p_1)$. Induction on length therefore removes all repetitions.

Any path visiting a vertex outside the support acts by zero. A simple internal path from top to bottom can only descend. The first ascending step would revisit a vertex, since all preceding steps descend exactly one position from the top. Write the descending word omitting the intervening $\mathsf D$ cuts. In $S_2$ it must start with $b_L$ and end with $a_1$. In $S_1$ it must start with $a_L$ and end with $b_1$. For $2\le i\le L$, differentiation at $c_{i-2}$ gives the equality in traversal order
\[
 U_i\,a_i D_{i-1} b_{i-1} H_{i-2}
 \ =\ H_i\, b_i D_{i-1} a_{i-1} U_{i-2}.
\]
In $S_2$ the right side has no end cuts. Move the first $a$ towards the start of the word by this relation. Each exchange either preserves the path map or gives zero because of the missing cut at cell 0 or $L$. At the latest the exchange at $i=L$ introduces the missing cut $U_L$. In $S_1$ use the same relation in the reverse direction to move the first $b$ towards the start, ending with the missing cut $H_L$. This proves the claim.

Take the pivot at the bottom and $\lambda=1$ in Section~\ref{sec:pivot}. Since $w$ vanishes on the support, every occupied vertex other than the bottom has positive perturbed weight. The submodule generated by the whole top space misses the bottom, so it has positive weight for every $m\ge1$. This contradicts semistability and completes the proof.
\end{proof}

\paragraph{Example.} Taking $p=5$, $q=1$ gives $\mathsf H\mathsf D^4\mathsf U$. The support with masks $(1,3,3,3,3,2)$ is the remaining case at $K=6$ in the first table. A descending path starting with $b_5 g_4 b_4 g_3 a_3$ has the same map as one starting with $b_5 g_4 a_4 g_3 b_3$ by the derivative at $c_2$. Now the derivative at $c_3$ replaces $b_5g_4a_4$ by $U_5a_5g_4 b_4$, which vanishes at the missing half of cell 5. This illustrates why an arbitrarily long arc needs only the same exchange of two adjacent letters.
\section{The diagonal and completion of the proofs}\label{sec:bps}
\subsection{The diagonal formula and the cyclic triangle}\label{sec:diagonal}
For a toric quiver with potential, let \(n_{\partial}\) and \(n_{\mathrm{int}}\) be the numbers of boundary and interior lattice points of its toric diagram. Descombes's diagonal formula~\cite[Proposition~3.5(i), Theorem~3.8]{Des}, with \(\mathbb L^{1/2}=-y\) in the normalization of~\cite[(5.5)--(5.6)]{MP}, gives
\begin{equation}\label{eq:toric-diagonal}
  \Omega_*(n\regvec;y)=(-y)^{-3}[\widetilde X]=-y^3-(n_{\partial}-3+n_{\mathrm{int}})y-n_{\mathrm{int}} y^{-1},\qquad n\ge1\,.
\end{equation}
Here $\widetilde X$ is the smooth toric crepant resolution obtained at a generic thin weight. The McKay quiver with potential is the toric model of the cyclic quotient~\cite[\S\S6.2, 6.10]{MP}. Its diagram is the triangle on the three coordinate unit vectors in the height-one plane of the quotient lattice
\begin{equation*}
  \Lambda_N=\mathbb Z^3+\mathbb Z\,\tfrac1N(1,1,-2),
  \qquad \operatorname{ht}(u)=u_1+u_2+u_3\,.
\end{equation*}
The added generator has height zero and order \(N\) modulo \(\mathbb Z^3\). The triangle therefore has normalized area \(N\) in the induced lattice. On either edge where \(u_1=0\) or \(u_2=0\), a point of \(\Lambda_N\) has trivial class modulo \(\mathbb Z^3\). On the edge \(u_3=0\), the class \(j\in\mathbb Z/N\mathbb Z\) must satisfy \(2j=0\). The only additional boundary point is the midpoint of this last edge when \(N\) is even. Thus \(n_{\partial}=3\) for odd \(N\) and \(n_{\partial}=4\) for even \(N\). 

\subsection{The quadrilateral and the pentagon}\label{sec:polygons}
We compute the matching polygons of the word constructions directly. For a matching $P$ denote the indicator of an arrow $\alpha$ by $P(\alpha)$. Let $F$ be the first vertex of a fixed pair, taking the left pair in Figure~\ref{fig:split} when there is a split. Put
\[
 j=P(a_F)-P(b_F),\qquad d=\deg_P(\gamma),
\]
where $\gamma$ runs once around the forward cycle, taking $a$ on every doublet and the unique forward arrow across every impurity. In the split block use $x,h,z,k$ in that order after $a_F$. The first coordinate evaluates the signed cycle $a_F-b_F$. In this section $d$ denotes a scalar degree, while $\dv$ remains a dimension vector. By~\eqref{eq:polygon}, differences of the pairs $(j,d)$ evaluate integral cohomology classes. If they generate $\Z^2$, evaluation on the two cycles is a surjection between rank-two lattices and hence an isomorphism.

Subtracting the two face equations using the same return arrow shows that $P(a_i)-P(b_i)$ is constant across each ordinary gap, including its forward doublet. The two faces of an impurity gap give the same equality between its flanking pairs. Thus this difference is $j$ on all intact doublets, since even after the split the complementary chain joins $D$ to $F$.

In the standard construction $j=1$ forces every $a$ and excludes all other arrows, giving $d=p+q$. Similarly $j=-1$ gives $d=0$. When $j=0$ the two arrows of each doublet have the same indicator. Each gap and its preceding pair contribute at most one to $d$, by a face equation. Taking all returns gives $d=0$ and taking all forward arrows across gaps gives $d=p$. Replacing a single impurity return by the corresponding forward arrow in the first matching gives $d=1$. Hence the degree differences include a vertical unit and a vector of first coordinate one. As in Section~\ref{sec:examples}, this proves that the two cycles are an integral basis. The polygon has corners
\[
 (-1,0),\quad (0,0),\quad (1,p+q),\quad (0,p).
\]

In the split construction abbreviate the indicator of a local arrow by its letter. For $j=1$, the six equations of~\eqref{eq:split} give
\[
 u=r=t=v=k=0,\qquad x=z=1-h,\qquad s=h .
\]
Both values of $h$ occur, giving $d=p+q-h$. For $j=-1$ only $u,v$ are selected locally and $d=0$. For $j=0$ put $\epsilon_i=P(a_i)=P(b_i)$ on intact doublets. The equations give
\[
 u=x+h,\qquad v=z+h,\qquad
 \epsilon_F+x+h+r=1,\qquad \epsilon_D+z+h+k+t=1.
\]
In particular $\epsilon_F+x+h+z+k\le2$. The other $p-2$ gaps contribute at most one each with their preceding pairs, so $0\le d\le p$. All returns outside the block together with $r,s,t$ give zero. All gap forwards outside the block together with $x,u,k$ give $p$. Here the two choices at $j=1$ supply the vertical unit, and a difference from $j=0$ gives first coordinate one. The lattice polygon therefore has corners
\[
 (-1,0),\quad (0,0),\quad (1,p+q-1),\quad (1,p+q),\quad (0,p).
\]
These become the corners of~\cite[Fig.~12]{HKW} under $(j,d)\mapsto(1-j,p(1+j)-d)$. Both polygon calculations allow noncoprime parameters. The sides are primitive because the nonvertical ones have horizontal displacement one and the vertical one has length one. The normalized areas are $2p$ and $2p+1$.

\subsection{The hexagon for the horizontal cuts}\label{sec:hex-polygon}
Use the cell indices of Section~\ref{sec:hex} and let the arrow variables of~\eqref{eq:virtual} now be matching indicators. The face equations become
\[
 A_i+B_{i-1}+C_{i-2}=B_i+A_{i-1}+C_{i-2}=1 .
\]
Hence $j=A_i-B_i$ is independent of $i$. Both $A_i$ and $B_i$ are in $\{0,1\}$. Indeed, the two faces containing $a_i$ forbid it together with either $U_i$ or $U_{i-1}$, and there is only one $\mathsf U$ cell. The same reasoning applies to $b_i$ and the $\mathsf H$ cut. Our second coordinate is
\[
 d=\sum_i(a_i+D_i+U_i-H_i)=\sum_i(A_i+D_i-U_i-H_i).
\]
More explicitly, interpreting each cut as its arrow or as the zero chain, put
\[
 \gamma_i=a_i-b_i+U_i+U_{i-1}-H_i-H_{i-1},\qquad
 \eta_0=\sum_i(a_i+D_i+U_i-H_i).
\]
The side incidences in Section~\ref{sec:hex-faces} give $\partial\gamma_i=\partial\eta_0=0$ with $\partial\alpha=\basisvec{t(\alpha)}-\basisvec{s(\alpha)}$. The corrections in $\gamma_i$ close the two ends of $a_i-b_i$. In $\eta_0$ the descending circuit crosses a cut forward in $\mathsf D,\mathsf U$ and backward in $\mathsf H$. Thus $(j,d)=(\deg_P\gamma_i,\deg_P\eta_0)$.

If $j=1$, then $A_i=1$ and $B_i=C_i=0$ for every $i$. No $\mathsf D$ or $\mathsf H$ cut is selected. Either choice of the $\mathsf U$ cut is possible, since $a_i=1-U_i-U_{i-1}$ and $c_i=U_{i+1}$ solve the equations. Thus $d=K$ or $K-1$. For $j=-1$ interchange $a,b$ and $\mathsf U,\mathsf H$, giving $d=0$ or $-1$.

For $j=0$ write $\epsilon_i=A_i=B_i$. Since
$c_{i-1}=1-\epsilon_i-\epsilon_{i+1}-D_i+U_i+H_i\ge0$, the matching equations give
\[
 \epsilon_i+\epsilon_{i+1}\le1-D_i+U_i+H_i,\qquad
 2d\le K+\sum_i(D_i-U_i-H_i)\le K+r=2p .
\]
Also $d\ge0$, since selecting either of the two exceptional cuts forces two consecutive $\epsilon_i$ to be one, and at most two units are subtracted. Taking all $c_i$ gives $d=0$. For $d=p$ select all $\mathsf D$ cuts and neither exceptional cut, put $c_i=0$, and take $a_i=b_i=\epsilon_i$ with $\epsilon_i+\epsilon_{i+1}=1-D_i$. This is possible by setting both ends of every $\mathsf D$ step to zero and alternating on the remaining $2q$ steps.

The two points at $j=1$ give a vertical unit, and a difference from $j=0$ gives first coordinate one. Thus the cycles give integral lattice coordinates. The polygon has corners
\[
 (-1,-1),\quad(0,0),\quad(1,K-1),\quad(1,K),\quad(0,p),\quad(-1,0).
\]
Under $(j,d)\mapsto(1-j,p(1+j)-d)$ these are precisely the six points in~\cite[(3.1)]{OY}. All sides are primitive. The normalized area is $2p+2$, so there are $p-1$ interior lattice points.

\subsection{Completion of the proofs}
By Pick's formula, $2n_{\mathrm{int}}+n_{\partial}-2$ is the normalized area. Combining the diagrams above and those in Section~\ref{sec:examples} with~\eqref{eq:toric-diagonal} gives
\begin{center}
\begin{tabular}{lccc}
\toprule
Quiver & $n_{\partial}$ & $n_{\mathrm{int}}$ & $\Omega_*(n\regvec;y)$ for $n\ge1$\\ \midrule
Cyclic, $N=2r+1$ & 3 & $r$ & $-y^3-ry-r y^{-1}$\\
Cyclic, $N=2r$ & 4 & $r-1$ & $-y^3-ry-(r-1)y^{-1}$\\
Standard $Y^{p,q}$ & 4 & $p-1$ & $-y^3-py-(p-1)y^{-1}$\\
Split $X^{p,q}$ & 5 & $p-1$ & $-y^3-(p+1)y-(p-1)y^{-1}$\\
Horizontal $Z^{p,q}$ & 6 & $p-1$ & $-y^3-(p+2)y-(p-1)y^{-1}$\\
Listed $X$ phases & 5 & 2 & $-y^3-4y-2y^{-1}$\\
Listed $Z$ phases & 6 & 2 & $-y^3-5y-2y^{-1}$\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}[Proof of Theorems~\ref{thm:cyclic} and~\ref{thm:spectrum}]
On a single vertex there are no loops in any of these quivers. The semistable stack in degree $m\basisvec{i}$ is the classifying stack of $\mathrm{GL}_m$ with its virtual normalization. By~\eqref{eq:stack} its series is the quantum dilogarithm~\cite[Example~2.7]{MP},
\[
 \sum_{m\ge0}\frac{(-y)^{m^2}}{[\mathrm{GL}_m]}T^m
 =\Exp\!\left(\frac{T}{y^{-1}-y}\right).
\] By~\eqref{eq:ray} the integer invariant is one at $\basisvec{i}$ and zero at $m\basisvec{i}$ for $m>1$. The diagonal values were computed above.

In the cyclic quiver take a nonconstant dimension vector supported on at least two vertices. When $\theta_{\dv}\ne0$, Proposition~\ref{thm:criterion} and Lemma~\ref{lem:boundary} give an admissible weight with empty semistable locus in each degree on the ray. When $\theta_{\dv}=0$, the Fourier calculation in Section~\ref{sec:cyclic} gives even $N$ and alternating entries. Lemma~\ref{lem:rigid} excludes primitive entries differing by more than one together with all their multiples. For consecutive primitive entries Proposition~\ref{prop:alternating} gives $-y$ in the primitive degree and zero at its higher multiples.

For the other quivers, Lemma~\ref{lem:ysupport} and Propositions~\ref{prop:split}, \ref{prop:finite}, \ref{prop:atlas} and~\ref{prop:OY} verify the hypothesis on proper supports in the respective cases. Theorem~\ref{thm:transfer} now excludes every remaining dimension vector.
\end{proof}

At $N=5$, Theorem~\ref{thm:cyclic} recovers~\cite[(6.66)]{MP} in every degree. Only $\basisvec{i}$ and $n\regvec$ for $n\ge1$ contribute. The split $X^{2,1}$ quiver has the same number of vertices and the same contributing vectors. Their respective diagonal invariants are
\[
 -y^3-2y-2y^{-1}\qquad\text{and}\qquad -y^3-3y-y^{-1}.
\]
The pentagon has two more boundary points and one fewer interior point than the cyclic triangle.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Index of notation}
\section*{Index of notation}
\noindent The page numbers link to definitions. In an arrow with a single vertex subscript the subscript is the tail. For the hexagon construction it is the cell containing the tail.
\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.255\linewidth}p{.61\linewidth}r@{}}
\toprule
Symbol & Meaning & Page\\
\midrule
\multicolumn{3}{@{}l}{\textit{Representations and invariants}}\\
$Q_0,Q_1,s,t$ & Vertices, arrows, tail and head & \pageref{sec:notation}\\
$[\alpha_1\cdots\alpha_l]$ & Cycle in traversal order, product $\alpha_l\cdots\alpha_1$ & \pageref{eq:paths}\\
$\partial_\alpha W,\ J$ & Cyclic derivative and ordinary Jacobian algebra & \pageref{eq:paths}\\
$\dv,\uv,\primvec$ & Dimension vector, test vector and primitive ray generator & \pageref{par:dim}\\
$\basisvec i,\one_S,\regvec$ & Vertex vector, indicator of $S$ and all-ones vector & \pageref{par:dim}\\
$\ell,\mu_\chi,\dv^\perp$ & Total dimension, slope and weights annihilating $\dv$ & \pageref{par:weights}\\
$\theta_{\dv},\operatorname{rad}Q$ & Attractor weight and radical of the skew form & \pageref{eq:weight}\\
$\tau,\sigma$ & Admissible weight for $\dv$ and generic thin weight & \pageref{eq:admissible}\\
$V_{\dv},G_{\dv},f_{\dv}$ & Representation space, change of bases and trace of $W$ & \pageref{eq:rep}\\
$P_c,\mathbb L,y$ & Weight realization, affine line and refinement variable & \pageref{par:stack}\\
$A_\tau,A_*,\Omega_*$ & Stack coefficient, attractor coefficient and BPS invariant & \pageref{par:bps}\\
$\psi_k,\Exp$ & Adams operation and plethystic exponential & \pageref{eq:adams}\\
\midrule
\multicolumn{3}{@{}l}{\textit{Geometry and support tests}}\\
$r_\alpha,P,\Delta_Q$ & Charge, perfect matching and matching polygon & \pageref{eq:R}\\
$\deg_P(\gamma)$ & Evaluation of the matching indicator on a chain & \pageref{par:matching}\\
$X,\thinmod,\pi$ & Central spectrum, thin moduli space and resolution & \pageref{sec:hyp}\\
$\univfam,\mathcal R_i$ & Universal family and vertex line bundle & \pageref{hyp:thin}\\
$K^\bullet,L_\chi$ & Relative Ext complex and weight line bundle & \pageref{eq:line}\\
$H_M,s_M$ & Locus of nonzero Hom in either direction and determinant section & \pageref{lem:det}\\
$\Pi,\eta$ & Plane spanned by $\regvec,\dv$ and a weight in $\Pi^\perp$ & \pageref{lem:locus}\\
$w_i,\xi_i,\beta_i$ & Support weight, pivot correction and sign test & \pageref{sec:pivot}\\
$E_0,E$ & Internal arrows and retained arrows in the support test & \pageref{lem:pivot}\\
\midrule
\multicolumn{3}{@{}l}{\textit{Families and local coordinates}}\\
$\parvec_\epsilon,D_N$ & Parity indicator and cyclic diagonal invariant & \pageref{thm:cyclic}\\
$\mathcal Y_{p,q},\mathcal X_{p,q},\mathcal Z_{p,q}$ & Index sets for the three word constructions & \pageref{eq:parameters}\\
$\mathcal A_X,\mathcal A_Z$ & Individual phases indexed by model and phase & \pageref{sec:atlas}\\
$\lambda_{\rm par}, R_n$ & Parity weight and stable module of dimensions $(n,n+1)$ & \pageref{sec:even}\\
$F_j,L_j,K_j$ & Kronecker pair, source and target & \pageref{par:pairs}\\
$A_j,B_j,\kappa_j$ & Paired vertices and type of the following gap & \pageref{sec:cells}\\
$L,R,h$ & Two vertices of the split and the arrow joining them & \pageref{eq:split}\\
$K,r,v_i(k)$ & Number of cells, length of the $\mathsf D$ run and vertex on side $k$ & \pageref{sec:hex-faces}\\
$D_i,U_i,H_i$ & Cut arrow or empty word, according to cell type & \pageref{eq:OYfaces}\\
$S_1,S_2$ & Complementary arc supports & \pageref{eq:arcs}\\
$n_\partial,n_{\rm int}$ & Boundary and interior lattice point counts & \pageref{eq:toric-diagonal}\\
$(j,d)$ & Scalar degree coordinates on a matching polygon & \pageref{sec:polygons}\\
\bottomrule
\end{tabular}
\end{center}

\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, prepare the figures, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\clearpage
\phantomsection
\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}